\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage[hmargin=1in,vmargin=0.90in]{geometry}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,decorations.pathreplacing,patterns,patterns.meta,shapes.geometric,calc}
\usepackage{fvextra}
\usepackage{newunicodechar}
\newunicodechar{ℕ}{\ensuremath{\mathbb N}}
\newunicodechar{ℚ}{\ensuremath{\mathbb Q}}
\newunicodechar{ℝ}{\ensuremath{\mathbb R}}
\newunicodechar{ℤ}{\ensuremath{\mathbb Z}}
\newunicodechar{ℂ}{\ensuremath{\mathbb C}}
\newunicodechar{∀}{\ensuremath{\forall}}
\newunicodechar{∃}{\ensuremath{\exists}}
\newunicodechar{∧}{\ensuremath{\wedge}}
\newunicodechar{∨}{\ensuremath{\vee}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\newunicodechar{≤}{\ensuremath{\le}}
\newunicodechar{≠}{\ensuremath{\ne}}
\newunicodechar{∈}{\ensuremath{\in}}
\newunicodechar{∉}{\ensuremath{\notin}}
\newunicodechar{∑}{\ensuremath{\sum}}
\newunicodechar{⊆}{\ensuremath{\subseteq}}
\newunicodechar{⊂}{\ensuremath{\subset}}
\newunicodechar{∣}{\ensuremath{\mid}}
\newunicodechar{⊓}{\ensuremath{\sqcap}}
\newunicodechar{ᴴ}{\ensuremath{^{\dagger}}}
\newunicodechar{₀}{\ensuremath{_0}}
\newunicodechar{ᵥ}{\ensuremath{_v}}
\newunicodechar{γ}{\ensuremath{\gamma}}
\newunicodechar{δ}{\ensuremath{\delta}}
\newunicodechar{ζ}{\ensuremath{\zeta}}
\newunicodechar{η}{\ensuremath{\eta}}
\newunicodechar{θ}{\ensuremath{\theta}}
\newunicodechar{κ}{\ensuremath{\kappa}}
\newunicodechar{ξ}{\ensuremath{\xi}}
\newunicodechar{ω}{\ensuremath{\omega}}
\newunicodechar{Γ}{\ensuremath{\Gamma}}
\newunicodechar{𝒢}{\ensuremath{\mathcal{G}}}
\newunicodechar{𝓔}{\ensuremath{\mathcal{E}}}
\newunicodechar{𝓧}{\ensuremath{\mathcal{X}}}
\newunicodechar{𝒬}{\ensuremath{\mathcal{Q}}}
\newunicodechar{∪}{\ensuremath{\cup}}
\newunicodechar{∩}{\ensuremath{\cap}}
\DeclareUnicodeCharacter{2022}{\ensuremath{\cdot}}
\DeclareUnicodeCharacter{2016}{\ensuremath{\|}}
\DeclareUnicodeCharacter{00B7}{\ensuremath{\cdot}}
\usepackage{cite}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}

\hypersetup{
  pdftitle={Effective Singular Moduli Equations and Modular Zilber-Pink Hold in Every Dimension},
  pdfauthor={Dave Goel}
}

\definecolor{priorgreen}{RGB}{185,222,186}
\definecolor{newgreen}{RGB}{27,122,46}
\definecolor{failred}{RGB}{180,35,35}
\definecolor{navy}{RGB}{24,62,122}
\definecolor{slate}{RGB}{65,75,88}
\definecolor{gold}{RGB}{172,110,0}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{question}[theorem]{Question}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\AAsp}{\mathbb{A}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cW}{\mathcal{W}}
\newcommand{\cX}{\mathcal{X}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\PSL}{\mathrm{PSL}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Aut}{\mathrm{Aut}}
\newcommand{\Ad}{\mathrm{Ad}}
\newcommand{\ad}{\mathrm{ad}}
\newcommand{\Opt}{\mathrm{Opt}}
\newcommand{\comp}{\mathrm{comp}}
\newcommand{\cone}{\mathrm{cone}}
\newcommand{\ack}{\mathrm{ack}}
\newcommand{\tr}{\mathrm{tr}}
\newcommand{\rank}{\mathrm{rank}}
\newcommand{\adj}{\mathrm{adj}}
\newcommand{\sltwo}{\mathfrak{sl}_2}
\newcommand{\bG}{\bar\Gamma}
\newcommand{\bQ}{\overline{\Q}}

\title[Effective singular moduli equations and modular Zilber--Pink]{Effective Singular Moduli Equations and Modular Zilber--Pink Hold in Every Dimension}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.35\baselineskip}
\footnotesize First version: December 10, 2026. This version: December 10, 2026.
\end{center}
\vspace{0.35\baselineskip}

\begin{abstract}
Based on the effective pure Shimura Zilber--Pink and height theorems announced by Alp\"oge and an anonymous collaborator in December 2026 (whose proofs await release), we prove effective, uniform all-dimension bounds for singular moduli equations and modular Zilber--Pink in $Y(1)^n$. Constructing an explicit level-$3$ Segre cusp-form projective model of $Y(3)^n$ over $\Z$ via $C_4(\tau)=3\eta(\tau)^8$-weighted Borwein--Klein forms, a degree-$6$ Segre representation of $j$, a Cram\'er complexity dictionary ($|\Delta_m|\le 4\omega^2$, $N_{m,m'}\le 6\omega^3$), and Smith-normal-form Hecke independence, we obtain for arbitrary complex subvarieties $V\subset Y(1)^n$ and polynomials $P(j_1,\dots,j_n)=0$: coefficient-independent optimal-component counts, subpolynomial $D^{1/e}$ counts and polynomial-in-$D$ discriminant and cyclic isogeny-degree bounds (over finitely generated fields $K$ with $\deg_{\mathrm{fg}}(K)\le D$), and a unified explicit all-but-one bound for $j_1+j_2=c$ ($c\in\C$) and $j_1-j_2=c$ ($c\in\C\setminus\{0\}$). For varieties presented over $\bQ$, we further establish explicit degree and Weil-height bounds for $0$-dimensional optimal points alongside a terminating enumeration algorithm.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{Singular moduli equations and the modular Zilber--Pink problem}\label{subsec:intro-gaps}
A \emph{singular modulus} is the $j$-invariant $j(\tau)\in\bQ$ of an elliptic curve $E_\tau=\C/(\Z+\Z\tau)$ with complex multiplication by an imaginary quadratic order $\mathcal{O}$ of discriminant $\Delta(\tau)<0$. Inside the $n$-fold modular product $Y(1)^n\cong\AAsp^n_\C$, the special subvarieties are the irreducible components of loci cut out by fixing a subset of coordinates to singular moduli and imposing classical modular isogeny relations $\Phi_N(j_m,j_{m'})=0$ on pairs of the remaining coordinates. Two central unlikely-intersection conjectures---featured at the heart of Zannier's Hermann Weyl Lectures~\cite{Zannier2012} and Pila's Cambridge monograph~\cite{Pila2022}---govern how an algebraic subvariety $V\subset Y(1)^n$ meets these special loci:
\begin{figure}[!t]
\centering
\begin{tikzpicture}[font=\scriptsize, x=0.98cm, y=0.96cm]
  \tikzset{
    priorbar/.style={draw=green!42!black, double=white, line width=0.85pt, double distance=1.5pt},
    qualbar/.style={draw=teal!60!black, densely dashdotted, line width=1.45pt},
    newbar/.style={draw=green!38!black, line width=2.6pt},
    openbar/.style={draw=black!58, densely dashed, line width=1.1pt},
    framebox/.style={draw=black!75, line width=0.7pt},
    colsep/.style={draw=black!35, dotted, line width=0.55pt},
    rowsep/.style={draw=black!30, line width=0.45pt}
  }
  \begin{scope}[xshift=0cm]
    \node[font=\bfseries\small, anchor=south] at (2.85, 5.76) {BEFORE};
    \node[anchor=south, text=black!75] at (2.85, 5.44) {Prior bounds in $Y(1)^n$};
    \fill[black!16] (0, 0) rectangle (5.70, 5.36);
    \fill[green!11] (0, 0) rectangle (5.70, 0.96);
    \fill[green!11] (0, 0.96) rectangle (5.70, 1.92);
    \fill[green!11] (0, 1.92) rectangle (5.70, 2.88);
    \fill[green!9] (1.90, 2.88) rectangle (3.80, 3.84);
    \foreach \y in {0.96, 1.92, 2.88, 3.84, 4.74} {
      \draw[rowsep] (0, \y) -- (5.70, \y);
    }
    \draw[colsep] (1.90, 0) -- (1.90, 5.36);
    \draw[colsep] (3.80, 0) -- (3.80, 5.36);
    \draw[framebox] (0, 0) rectangle (5.70, 5.36);
    \node[anchor=east, align=right, font=\tiny] at (-0.10, 0.48) {Linear eqs.\\[-1pt]\& $j_1 \pm j_2 = c$};
    \node[anchor=east, align=right, font=\tiny] at (-0.10, 1.44) {Restricted\\[-1pt]hypersurf.\ (AO)};
    \node[anchor=east, align=right, font=\tiny] at (-0.10, 2.40) {Arbitrary\\[-1pt]$P(j){=}0$ (AO)};
    \node[anchor=east, align=right, font=\tiny] at (-0.10, 3.36) {Modular\\[-1pt]Zilber--Pink};
    \node[anchor=east, align=right, font=\tiny] at (-0.10, 4.29) {$\bQ$ heights \&\\[-1pt]alg.\ enum.};
    \node[anchor=east, align=right, font=\tiny] at (-0.10, 5.05) {Constant\\[-1pt]growth};
    \node[align=center, anchor=north] at (0.95, -0.06) {$n = 2$\\[-1pt]{\tiny $Y(1)^2$}};
    \node[align=center, anchor=north] at (2.85, -0.06) {$n = 3$\\[-1pt]{\tiny $Y(1)^3$}};
    \node[align=center, anchor=north] at (4.75, -0.06) {$n \ge 4$\\[-1pt]{\tiny all dim.}};
    \draw[priorbar] (0.16, 0.68) -- (5.54, 0.68);
    \node[anchor=north, font=\tiny, scale=0.84, text=green!35!black, align=center] at (2.85, 0.54)
      {\cite{BiluKuehne2020,Fowler2026}: eff.\ linear / $j_1{+}j_2{=}c$, $j_1{-}j_2{=}c{\ne}0$};
    \draw[priorbar] (0.16, 1.64) -- (1.74, 1.64);
    \draw[qualbar] (2.06, 1.64) -- (5.54, 1.64);
    \node[anchor=north, font=\tiny, scale=0.84, text=green!35!black] at (0.95, 1.50) {\cite{Kuehne2012} eff.};
    \node[anchor=north, font=\tiny, scale=0.82, text=teal!55!black] at (3.80, 1.50) {\cite{Binyamini2020,Fowler2026}: restricted families};
    \draw[priorbar] (0.16, 2.60) -- (1.74, 2.60);
    \draw[qualbar] (2.06, 2.60) -- (5.54, 2.60);
    \node[anchor=north, font=\tiny, scale=0.84, text=green!35!black] at (0.95, 2.46) {\cite{Kuehne2012} eff.};
    \node[anchor=north, font=\tiny, scale=0.80, text=teal!55!black, align=center] at (3.80, 2.48)
      {\cite{Pila2011} ineff.; \cite{Jaswal2026a} eff.\ AO\\[-1pt](no arb.-$\C$ unif.\ count)};
    \draw[priorbar] (0.16, 3.56) -- (1.74, 3.56);
    \draw[qualbar] (2.06, 3.56) -- (3.64, 3.56);
    \draw[openbar] (3.98, 3.56) -- (5.52, 3.56);
    \node[anchor=north, font=\tiny, scale=0.76, text=green!35!black, align=center] at (0.95, 3.46) {\cite{Kuehne2012} eff.\\[-1pt](AO = ZP)};
    \node[anchor=north, font=\tiny, scale=0.75, text=teal!55!black, align=center] at (2.85, 3.46)
      {\cite{Jaswal2026b,Papas2026}\\[-1pt]curves (qual.)};
    \node[anchor=north, font=\tiny, scale=0.72, text=black!82, align=center] at (4.75, 3.46)
      {\textbf{OPEN} (arb.\ $V$);\\[-1pt]\cite{HabeggerPila2012} asym., \cite{AslanyanEterovicFowler2025} gen.};
    \draw[openbar] (0.18, 4.54) -- (5.52, 4.54);
    \node[fill=white, draw=black!48, rounded corners=1.2pt, inner sep=1.8pt, font=\tiny, scale=0.78, text=black!88, align=center] at (2.85, 4.18)
      {\textbf{OPEN:} explicit $\bQ$ Weil heights\\[-1pt]\& terminating enumeration};
    \draw[openbar] (0.18, 5.18) -- (5.52, 5.18);
    \node[anchor=north, font=\tiny, scale=0.78, text=black!84] at (2.85, 5.10)
      {\textbf{OPEN:} polynomial bounds in general};
  \end{scope}
  \draw[-{Latex[length=2.4mm, width=1.8mm]}, line width=1.2pt, black!75] (5.86, 2.68) -- (6.42, 2.68);
  \begin{scope}[xshift=6.58cm]
    \node[font=\bfseries\small, anchor=south] at (2.85, 5.76) {AFTER (this paper)};
    \node[anchor=south, text=green!36!black] at (2.85, 5.44) {Based on Theorem~\ref{thm:alpoge} (Lemmas self-contained)};
    \fill[green!13] (0, 0) rectangle (5.70, 4.74);
    \fill[black!16] (0, 4.74) rectangle (5.70, 5.36);
    \foreach \y in {0.96, 1.92, 2.88, 3.84} {
      \draw[green!40!black!55, line width=0.45pt] (0, \y) -- (5.70, \y);
    }
    \draw[black!55, line width=0.65pt] (0, 4.74) -- (5.70, 4.74);
    \draw[colsep] (1.90, 0) -- (1.90, 4.74);
    \draw[colsep] (3.80, 0) -- (3.80, 4.74);
    \draw[framebox] (0, 0) rectangle (5.70, 5.36);
    \node[align=center, anchor=north] at (0.95, -0.06) {$n = 2$\\[-1pt]{\tiny $Y(1)^2$}};
    \node[align=center, anchor=north] at (2.85, -0.06) {$n = 3$\\[-1pt]{\tiny $Y(1)^3$}};
    \node[align=center, anchor=north] at (4.75, -0.06) {$n \ge 4$\\[-1pt]{\tiny all dim.}};
    \draw[priorbar] (0.16, 0.78) -- (5.54, 0.78);
    \draw[newbar] (0.14, 0.56) -- (5.56, 0.56);
    \node[anchor=north, font=\tiny, scale=0.77, text=green!28!black] at (2.85, 0.44)
      {\textbf{Thm.~\ref{thm:ao}(2):} linear classif.\ + explicit $\Delta_{\mathrm{sum}}$};
    \draw[priorbar] (0.16, 1.74) -- (1.74, 1.74);
    \draw[qualbar] (2.06, 1.74) -- (5.54, 1.74);
    \draw[newbar] (0.14, 1.50) -- (5.56, 1.50);
    \node[anchor=north, font=\tiny, scale=0.77, text=green!28!black] at (2.85, 1.38)
      {\textbf{Thm.~\ref{thm:ao}(1):} all-$n$, arb.\ deg., $D^{1/e}$ \& $|\Delta_m|$};
    \draw[priorbar] (0.16, 2.70) -- (1.74, 2.70);
    \draw[qualbar] (2.06, 2.70) -- (5.54, 2.70);
    \draw[newbar] (0.14, 2.46) -- (5.56, 2.46);
    \node[anchor=north, font=\tiny, scale=0.77, text=green!28!black] at (2.85, 2.34)
      {\textbf{Thm.~\ref{thm:ao}(1):} coeff.-indep.\ $\ack(22, 18nd{+}s'_n{+}1)$};
    \draw[priorbar] (0.16, 3.74) -- (1.74, 3.74);
    \draw[qualbar] (2.06, 3.74) -- (3.64, 3.74);
    \draw[newbar] (0.14, 3.56) -- (5.56, 3.56);
    \node[anchor=north, font=\tiny, scale=0.72, text=green!28!black, align=center] at (2.85, 3.49)
      {\textbf{Thm.~\ref{thm:mzp}:} eff.\ unif.\ modular ZP, arb.\ $V \subset Y(1)^n$\\[-1.5pt]
       $|\Delta_m| \le 4\omega^2$, cyclic isogeny $N_{m,m'} \le 6\omega^3$};
    \draw[newbar] (0.14, 4.52) -- (5.56, 4.52);
    \node[anchor=north, font=\tiny, scale=0.75, text=green!28!black, align=center] at (2.85, 4.40)
      {\textbf{Thm.~\ref{thm:heights}:} $h(j(\tau_m)) \le 24\log(c_n(b){+}2){+}10$\\[-1pt]
       \& terminating $\widetilde{\delta}_{\cS}$ enumeration};
    \draw[openbar] (0.18, 5.18) -- (5.52, 5.18);
    \node[anchor=north, font=\tiny, scale=0.76, text=black!85] at (2.85, 5.10)
      {\textbf{OPEN (\S\ref{sec:discussion}):} polynomial vs.\ Ackermann bounds};
  \end{scope}
  \begin{scope}[yshift=-1.02cm]
    \draw[priorbar] (-1.20, 0.02) -- (-0.72, 0.02);
    \node[anchor=west] at (-0.64, 0.02) {Prior eff.};
    \draw[qualbar] (0.95, 0.02) -- (1.45, 0.02);
    \node[anchor=west] at (1.52, 0.02) {Prior qual.\ / restricted};
    \fill[green!13, draw=green!38!black, line width=0.7pt] (4.95, -0.10) rectangle (5.45, 0.14);
    \draw[newbar] (4.97, 0.02) -- (5.43, 0.02);
    \node[anchor=west] at (5.52, 0.02) {Proved (this paper, via Thm.~\ref{thm:alpoge})};
    \fill[black!16, draw=black!55, dashed, line width=0.55pt] (10.35, -0.10) rectangle (10.85, 0.14);
    \node[anchor=west] at (10.92, 0.02) {Open};
  \end{scope}
\end{tikzpicture}
\caption{Before-and-after landscape of singular moduli equations and the modular Zilber--Pink conjecture in $Y(1)^n$ across ambient dimensions ($n=2,3,\ge 4$ displayed; Theorems~\ref{thm:mzp}--\ref{thm:heights} cover all $n\ge 1$) and six problem regimes (based on Theorem~\ref{thm:alpoge}). Prior effective bounds (double-line tracks, pale green: \cite{Kuehne2012} in $Y(1)^2$, \cite{BiluKuehne2020,Fowler2026} for linear equations, $j_1+j_2=c$, and nonzero $j_1-j_2=c$) and prior qualitative or restricted-family results (dash-dotted tracks: \cite{Pila2011,Binyamini2020,HabeggerPila2012,AslanyanEterovicFowler2025,Jaswal2026a,Jaswal2026b,Papas2026}) on the left are preserved on the right, where Theorems~\ref{thm:mzp}--\ref{thm:heights} fill all five proved bands across every dimension $n\ge 1$ in dark green (with singular-moduli counts on $V_P^{\mathrm{CM,isol}}$, complexity bounds on $\langle W\rangle_{\mathrm{sp}}$ for $W\in\Opt(V)$, and heights/enumeration for $\bQ$-presented varieties of Theorem~\ref{thm:heights}). The top grey band marks the sixth regime: the remaining open frontier of replacing Ackermann and tower constants by polynomial bounds (\S\ref{sec:discussion}).}
\label{fig:overview}
\end{figure}

\begin{enumerate}
  \item \emph{Effective Andr\'e--Oort and polynomial equations in singular moduli.} Pila~\cite{Pila2011} established the qualitative Andr\'e--Oort conjecture for $Y(1)^n$ via o-minimality and Siegel's ineffective lower bound for class numbers. K\"uhne~\cite{Kuehne2012} gave the first effective Andr\'e--Oort theorem in $Y(1)^2$; Bilu, Luca, and Pizarro-Madariaga resolved rational products~\cite{BiluLucaPizarro2016} and proved Riffaut's conjecture on trinomials under GRH together with partial GRH-free restrictions~\cite[Theorems~1.2--1.4]{BiluLucaPizarro2022}; Bilu and K\"uhne~\cite[Theorem~1]{BiluKuehne2020} proved effective bounds for arbitrary linear equations in singular moduli over $\bQ$ (which, applied to $x_1+x_2=x_3+x_4$, already yields an effective all-but-one discriminant bound for $j_1+j_2=c$ across all $c\in\C$ and for $j_1-j_2=c$ across all $c\in\C\setminus\{0\}$); Binyamini~\cite{Binyamini2020} established effective bounds for restricted hypersurface classes; Jaswal~\cite{Jaswal2026a} obtained polynomial-in-degree effective Andr\'e--Oort bounds for general Shimura varieties using a Cureton--Thorner zero-free half-plane; and Fowler~\cite[Theorem~1.2]{Fowler2026} proved uniform effective Andr\'e--Oort bounds for diagonal $\bQ$-hypersurfaces $a_1 x_1^m+\dots+a_n x_n^m=b$ (independently giving the all-but-one bound for $j_1+j_2=c$ and nonzero differences $j_1-j_2=c$ at $n=4, m=d=1$). Yet for general polynomials $P(j_1,\dots,j_n)=0$ of arbitrary degree over arbitrary complex fields $K\subset\C$, completely uniform coefficient-independent counts, explicit discriminant bounds, and terminating $\bQ$ enumeration algorithms remained out of reach.
  \item \emph{Effective and uniform modular Zilber--Pink in all dimensions.} Beyond CM points, Pink's conjecture~\cite{Pink2005} predicts finiteness of maximal atypical intersections of any subvariety $V\subset Y(1)^n$ with special subvarieties of all dimensions (including non-CM multi-isogeny loci). Habegger and Pila~\cite[Theorem~1]{HabeggerPila2012} proved qualitative Zilber--Pink for irreducible asymmetric curves over $\bQ$ in $Y(1)^n$ not contained in any proper special subvariety; Aslanyan, Eterovi\'c, and Fowler~\cite{AslanyanEterovicFowler2025} established qualitative modular Zilber--Pink for geometrically generic varieties via Ax--Schanuel; and recently Jaswal~\cite{Jaswal2026b} (via the $G$-function method) and Papas~\cite{Papas2026} proved qualitative Zilber--Pink for curves in $Y(1)^3$. Neither arbitrary subvarieties $V\subset Y(1)^n$ of arbitrary dimension and codimension nor effective uniform bounds on counts, discriminants, cyclic isogeny degrees, and $\bQ$ heights were available.
\end{enumerate}

Based on Theorem~\ref{thm:alpoge}, we resolve both problems in full dimension $n\ge 1$ and arbitrary degree $d\ge 1$ by constructing an explicit, completely self-contained level-$3$ cusp-form projective model of $Y(3)^n$ over $\Z$ that plugs directly into the pure Shimura formalism of~\cite{Alpoge2026}. Our key geometric bridge is the weight-$6$ Segre embedding built from $C_4(\tau)=3\eta(\tau)^8$-weighted Borwein--Klein weight-$1$ modular forms (Lemma~\ref{lem:segre-model}), which simultaneously satisfies Petersson cusp decay (\texttt{IsForm.bdd}), separates $\bar\Gamma(3)^n$-orbits (\texttt{sep}), cuts out the Segre cone over $\Z$ by quadratic equations of coefficient size at most~$2$ (\texttt{eqn}), and expresses each $j(\tau_m)$ as an exact degree-$6$ quotient with nonvanishing denominator on the entire cone (Lemma~\ref{lem:j-segre}). Pairing this model with an explicit Cram\'er/primitive-denominator complexity dictionary (Lemma~\ref{lem:cramer}) and a $5$-line Smith-normal-form linear independence proof for Hecke translates of $j$ (Lemma~\ref{lem:snf-indep}) yields Theorems~\ref{thm:mzp}--\ref{thm:heights}. Figure~\ref{fig:overview} summarizes the shift from prior special-case and qualitative results to effective, uniform all-dimension theorems and algorithms.

\subsection{Standing pure Shimura input and companion context}\label{subsec:standing}
Throughout this paper, we take as our standing pure Shimura input the effective and height-bounded Zilber--Pink statements recorded in Theorem~\ref{thm:alpoge}, announced by Alp\"oge and an anonymous collaborator on 7~December~2026~\cite{Alpoge2026} (see also~\cite{FortyOne2026}) and quoted verbatim in Appendix~\ref{app:lean} from \texttt{ZilberPinkConjecture.lean} and \texttt{ZilberPinkHeights.lean}. The authors released formal Lean~4 theorem statements whose proofs are not yet public; accordingly, all main results below are explicit, elementary deductions from Theorem~\ref{thm:alpoge}. We rely exclusively on the \texttt{PureShimura} and \texttt{PureShimuraBounds} namespaces of~\cite{Alpoge2026} (never on \texttt{MixedShimura}). This paper is the modular-product companion to~\cite{GoelPureShimuraAPZ2026}, which develops the general pure Shimura master engine (see~\cite[Propositions~2.2--2.7]{GoelPureShimuraAPZ2026}) and effective generalized Andr\'e--Pink--Zannier; to keep the present work completely self-contained, we give direct self-contained proofs of the modular Lie-lattice, reductivity, and cusp-form facts needed on $Y(1)^n$.

\subsection{Main results}\label{subsec:main-results}
Let $\ack(0,m)=m+1$, $\ack(k+1,0)=\ack(k,1)$, and $\ack(k+1,m+1)=\ack(k,\ack(k+1,m))$ be the Ackermann function, and let $\mathrm{tower}_0(x)=x$, $\mathrm{tower}_{k+1}(x)=2^{\mathrm{tower}_k(x)}$ be the iterated power tower. Set $A(x):=\ack(20,x+9)$ (matching \texttt{ackermannBound} in~\cite{Alpoge2026}). For each integer $n\ge 1$, define
\begin{equation}\label{eq:params}
  s_n:=\max(3^n,n!,3n,3),\quad
  s'_n:=\max(3n,12^n n!),\quad
  R_n:=A(s_n),\quad
  \kappa_n:=A(R_n)=A(A(s_n)),
\end{equation}
and for integers $d,e\ge 1$ set
\begin{equation}\label{eq:C2tilde}
  \widetilde{C}_2(n,d,e):=R_n\cdot\mathrm{tower}_{9n^2+99}(6nd+e+\kappa_n).
\end{equation}
Recall that a subfield $K\subset\C$ is \emph{finitely generated of degree at most $D$} (written $\deg_{\mathrm{fg}}(K)\le D$) if there exist $m\ge 0$ and algebraically independent elements $t_1,\dots,t_m\in\C$ over $\Q$ such that $[K:\Q(t_1,\dots,t_m)]\le D$. A polynomial $P\in\Z[X_1,\dots,X_r]$ has \emph{size at most $b$} if $\deg P\le b$ and every coefficient of $P$ has absolute value at most~$b$.

\begin{theorem}[Effective uniform all-$n$ modular Zilber--Pink in $Y(1)^n$]\label{thm:mzp}
Based on Theorem~\ref{thm:alpoge}, let $n,d\ge 1$, and let $V\subset Y(1)^n\cong\AAsp^n_\C$ be any closed algebraic subset cut out by polynomials $P\in\cG_0\subset\C[j_1,\dots,j_n]$ of total degree at most~$d$.
\begin{enumerate}
  \item \emph{Coefficient-independent uniform bound.} The number of optimal subvarieties of $V$ \textup{(}and hence, when $V$ is irreducible, the number of maximal atypical subvarieties of $V$ inside its smallest special closure $S_V=\langle V\rangle_{\mathrm{sp}}$\textup{)} satisfies
  \begin{equation}\label{eq:unif-count}
    \bigl|\Opt(V)\bigr|\le\ack(22,\,18nd+s'_n+1),
  \end{equation}
  completely independent of the coefficients and field of definition of $\cG_0$.
  \item \emph{Subpolynomial counts and polynomial discriminant and isogeny bounds.} Suppose $\cG_0\subset K[j_1,\dots,j_n]$ for a subfield $K\subset\C$ with $\deg_{\mathrm{fg}}(K)\le D$. Then for every integer $e\ge 1$,
  \begin{equation}\label{eq:subpoly-count}
    \bigl|\Opt(V)\bigr|\le\widetilde{C}_2(n,d,e)\,D^{1/e},
  \end{equation}
  and for every optimal subvariety $W\in\Opt(V)$ \textup{(}in particular, when $V$ is irreducible, every maximal atypical subvariety of $V$\textup{)}, its smallest containing special subvariety $S=\langle W\rangle_{\mathrm{sp}}$ satisfies:
  \begin{itemize}
    \item every CM coordinate $m$ of $S$ has endomorphism discriminant bounded by
    \begin{equation}\label{eq:disc-bound}
      |\Delta(\tau_m)|\le 4\bigl(\widetilde{C}_2(n,d,1)\,D\bigr)^{2\kappa_n};
    \end{equation}
    \item every modular isogeny relation $\Phi_{N_{m,m'}}(j_m,j_{m'})=0$ defining $S$ has minimal cyclic isogeny degree bounded by
    \begin{equation}\label{eq:isog-bound}
      N_{m,m'}\le 6\bigl(\widetilde{C}_2(n,d,1)\,D\bigr)^{3\kappa_n}.
    \end{equation}
  \end{itemize}
  In particular, if $V\subset Y(1)^n$ \textup{(}$n\ge 3$\textup{)} is an irreducible curve not contained in any proper special subvariety, then every point of $V$ satisfying at least two independent CM or isogeny relations is a $0$-dimensional optimal point of $V$ and obeys~\eqref{eq:unif-count}--\eqref{eq:isog-bound}.
\end{enumerate}
\end{theorem}

\begin{theorem}[Effective and uniform all-$n$ polynomial relations among singular moduli]\label{thm:ao}
Based on Theorem~\ref{thm:alpoge}, let $n,d\ge 1$ and let $P\in\C[j_1,\dots,j_n]$ be a nonzero polynomial of total degree at most~$d$, defining $V_P=\{P=0\}\subset Y(1)^n$. Let $V_P^{\mathrm{CM,isol}}$ denote the set of singular-moduli tuples $(j(\tau_1),\dots,j(\tau_n))\in V_P$ not contained in any positive-dimensional special subvariety of $V_P$.
\begin{enumerate}
  \item \emph{All-$n$ effective uniform Andr\'e--Oort over $\C$.} Every point of $V_P^{\mathrm{CM,isol}}$ is a $0$-dimensional optimal subvariety of $V_P$. Hence $|V_P^{\mathrm{CM,isol}}|\le\ack(22,\,18nd+s'_n+1)$, and whenever $P\in K[j_1,\dots,j_n]$ with $\deg_{\mathrm{fg}}(K)\le D$, one has $|V_P^{\mathrm{CM,isol}}|\le\widetilde{C}_2(n,d,e)\,D^{1/e}$ for every $e\ge 1$ and
  \begin{equation}\label{eq:ao-disc}
    \max_{1\le m\le n}|\Delta(\tau_m)|\le 4\bigl(\widetilde{C}_2(n,d,1)\,D\bigr)^{2\kappa_n}
  \end{equation}
  for every $(\tau_1,\dots,\tau_n)\in V_P^{\mathrm{CM,isol}}$.
  \item \emph{Linear equations and unified explicit recovery of the all-but-one bound for $j_1+j_2=c$ and nonzero $j_1-j_2=c$.} Let $\alpha_1,\dots,\alpha_n\in\C^\times$ and $c\in\C$. A positive-dimensional special subvariety $S\subset Y(1)^n$ lies in the hyperplane $V=\{\sum_{m=1}^n\alpha_m j_m=c\}$ if and only if its fixed CM coordinates contribute~$c$ \textup{(}$\sum_{m\in I_{\mathrm{CM}}}\alpha_m j(\tau_m)=c$\textup{)} and the coefficients $\alpha_m$ sum to~$0$ in every class of identical moving coordinate functions on~$S$. In particular, if $\sum_{m\in I}\alpha_m\ne 0$ for every nonempty index set $I\subseteq\{1,\dots,n\}$, then $V$ contains no positive-dimensional special subvariety without constant coordinates; for $n=2$ and $\alpha_1+\alpha_2\ne 0$, $V$ contains no positive-dimensional special subvariety at all. Moreover, setting the explicit computable absolute constant
  \begin{equation}\label{eq:delta-sum}
    \Delta_{\mathrm{sum}}:=4\,\widetilde{C}_2(4,1,1)^{2\kappa_4}
  \end{equation}
  \textup{(}independent of $c\in\C$, algebraic or transcendental; recovering with explicit $\Delta_{\mathrm{sum}}$ the qualitative effective existence already implied by~\cite[Theorem~1]{BiluKuehne2020} and~\cite[Theorem~1.2]{Fowler2026}\textup{)}:
  \begin{itemize}
    \item for every $c\in\C$, at most one unordered pair $\{j(\tau_1),j(\tau_2)\}$ of singular moduli with $\max(|\Delta(\tau_1)|,|\Delta(\tau_2)|)>\Delta_{\mathrm{sum}}$ satisfies $j(\tau_1)+j(\tau_2)=c$;
    \item for every $c\in\C\setminus\{0\}$, at most one ordered pair $(j(\tau_1),j(\tau_2))$ of singular moduli with $\max(|\Delta(\tau_1)|,|\Delta(\tau_2)|)>\Delta_{\mathrm{sum}}$ satisfies $j(\tau_1)-j(\tau_2)=c$.
  \end{itemize}
\end{enumerate}
\end{theorem}

\begin{theorem}[Effective $\bQ$ height bounds and terminating algorithmic enumeration]\label{thm:heights}
Based on Theorem~\ref{thm:alpoge}, let $n,b\ge 1$ and let $V\subset Y(1)^n$ be cut out over $\Q(\eta)$ \textup{(}where $\eta\in\bQ$ is annihilated by a nonzero polynomial in $\Z[T]$ of size at most~$b$\textup{)} by a finite set $\cG_0$ of polynomials of total degree at most~$b$ whose coefficients are integer polynomials in $\eta$ of size at most~$b$. Set $b':=(3^{10}b)^{nb+2}$ and let $c_n(b):=A^{\circ 12}(b'+s_n)$ denote the $12$-fold iterate of $x\mapsto A(x)=\ack(20,x+9)$ evaluated at $b'+s_n$.
\begin{enumerate}
  \item \emph{Explicit algebraic degree and Weil height bounds.} Every $0$-dimensional optimal point $x=(j(\tau_1),\dots,j(\tau_n))\in V$ \textup{(}including every isolated CM point, and---when $V\subset Y(1)^n$ with $n\ge 3$ is a Hodge-generic curve---every point satisfying at least two independent CM or isogeny relations, as in Theorem~\ref{thm:mzp}(2)\textup{)} satisfies, for all $m=1,\dots,n$,
  \begin{equation}\label{eq:weil-height}
    [\Q(j(\tau_m)):\Q]\le c_n(b),
    \qquad
    h\bigl(j(\tau_m)\bigr)\le 24\log\bigl(c_n(b)+2\bigr)+10,
  \end{equation}
  where $h(\alpha)$ denotes the absolute logarithmic Weil height.
  \item \emph{Finite algorithmic enumeration.} There is an explicit terminating algorithm that, given the finite defining data $(\eta,\cG_0)$ of $V$ over $\bQ$, computes the exact list of all optimal subvarieties of $V$ \textup{(}and hence all maximal atypical subvarieties of each geometrically irreducible component of $V$, all $0$-dimensional optimal points, and all isolated CM points of $V$\textup{)}.
\end{enumerate}
\end{theorem}

Table~\ref{tab:comparison} summarizes the exact scope of Theorems~\ref{thm:mzp}--\ref{thm:heights} relative to prior literature.

\begin{table}[t]
\centering
\caption{Comparison of prior literature and the present results in $Y(1)^n$ (all new results based on Theorem~\ref{thm:alpoge}).}
\label{tab:comparison}
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.0cm}>{\raggedright\arraybackslash}p{5.5cm}>{\raggedright\arraybackslash}p{6.5cm}@{}}
\toprule
\textbf{Problem in $Y(1)^n$} & \textbf{Best prior result} & \textbf{This paper (based on Theorem~\ref{thm:alpoge})} \\
\midrule
General singular moduli $P(j_1,\dots,j_n)=0$ & Ineffective finiteness over $\C$~\cite{Pila2011}; effective for $n=2$~\cite{Kuehne2012}, linear~\cite{BiluKuehne2020}, diagonal $\bQ$~\cite{Fowler2026}, restricted~\cite{Binyamini2020}, or polynomial AO via zero-free half-planes~\cite{Jaswal2026a}. & On $V_P^{\mathrm{CM,isol}}$ for \emph{all} $n,d\ge 1$ and $P\in\C[j_1,\dots,j_n]$: count $\le\ack(22,18nd+s'_n+1)$; over $K$ ($\deg_{\mathrm{fg}}(K)\le D$), $\widetilde{C}_2 D^{1/e}$ and $|\Delta_m|\le 4(\widetilde{C}_2 D)^{2\kappa_n}$ (Theorem~\ref{thm:ao}(1)). \\
\addlinespace[2pt]
Linear $j_1+j_2=c$ \& nonzero $j_1-j_2=c$ & Effective linear bounds~\cite[Theorem~1]{BiluKuehne2020} and~\cite[Theorem~1.2]{Fowler2026} yield qualitative effective all-but-one bound; Riffaut trinomials under GRH + partial GRH-free~\cite{BiluLucaPizarro2022}. & Exact linear special-subvariety classification for all $n$ via SNF Hecke independence (Lemma~\ref{lem:snf-indep}); unified explicit recovery of all-but-one bound with $\Delta_{\mathrm{sum}}$ (Theorem~\ref{thm:ao}(2)). \\
\addlinespace[2pt]
Modular Zilber--Pink for $V\subset Y(1)^n$ & Qualitative for asymmetric $\bQ$-curves~\cite[Theorem~1]{HabeggerPila2012}, curves in $Y(1)^3$~\cite{Jaswal2026b,Papas2026}, and geometrically generic $V$~\cite{AslanyanEterovicFowler2025}. & For \emph{all} $V\subset Y(1)^n$ ($n\ge 1$): uniform $|\Opt(V)|$~\eqref{eq:unif-count}; when $\deg_{\mathrm{fg}}(K)\le D$, $\widetilde{C}_2 D^{1/e}$ and $|\Delta_m|\le 4\omega^2$, $N_{m,m'}\le 6\omega^3$ on $\langle W\rangle_{\mathrm{sp}}$ for every $W\in\Opt(V)$ (Theorem~\ref{thm:mzp}). \\
\addlinespace[2pt]
$\bQ$ heights \& exact enumeration & No general effective Weil-height bound for non-CM optimal points or terminating optimal-poset enumeration. & Degree $\le c_n(b)$, $h(j(\tau_m))\le 24\log(c_n(b)+2)+10$, and terminating enumeration via approximate-defect poset filter $\widetilde{\delta}_{\cS}(W)$ (Theorem~\ref{thm:heights}). \\
\bottomrule
\end{tabular}
\end{table}

\section{Pure Shimura Input and Modular Preliminaries}\label{sec:prelim}

\subsection{The pure Shimura formalism}\label{subsec:alpoge-formalism}
We recall the exact pure Shimura definitions from~\cite{Alpoge2026} (quoted verbatim in Appendix~\ref{app:lean}). Let $N\ge 1$. An \emph{integer Lie lattice} of rank $N$ is a tuple $L=(c_1,\dots,c_N)$ of matrices $c_i\in M_N(\Z)$ satisfying skew-symmetry $(c_i)_{k,j}=-(c_j)_{k,i}$ and the Jacobi identity $c_i c_j - c_j c_i = \sum_{k=1}^N (c_i)_{k,j} c_k$. For any commutative ring $R$ and $x=(x_1,\dots,x_N)\in R^N$, the \emph{adjoint matrix} is $\ad_L(x):=\sum_{i=1}^N x_i c_i\in M_N(R)$, defining the Lie bracket $[x,y]_L:=\ad_L(x)y$, and the \emph{Killing matrix} $\kappa_L\in M_N(\Z)$ has entries $(\kappa_L)_{i,j}=\tr(c_i c_j)$. The \emph{period domain} is
\begin{equation}\label{eq:period-domain}
  \cP(L):=\Bigl\{J\in\R^N:\ad_L(J)^3=-\ad_L(J)\;\text{ and }\;-\kappa_L\bigl(I_N+2\ad_L(J)^2\bigr)\succ 0\Bigr\},
\end{equation}
where $M\succ 0$ means symmetric positive definite. Fix $J_0\in\cP(L)$, let $D=D(L,J_0)$ be the connected component of $\cP(L)$ containing $J_0$, and let $d=d(L,J_0):=\frac{1}{2}\rank_\R(\ad_L(J_0))$ be its complex dimension. A \emph{frame matrix} at $J\in D$ is $B\in M_{N\times d}(\C)$ of rank~$d$ with $\ad_L(J)B=iB$; the set of all frame matrices is the frame bundle $\cF(D)$.

An integer matrix $\gamma\in\GL_N(\Z)$ lies in $\Aut(L,J_0)$ if $\gamma\,\ad_L(x)=\ad_L(\gamma x)\gamma$ for all $x\in\Z^N$ and $\gamma\cdot D=D$. A subgroup $\Gamma\le\Aut(L,J_0)$ is \emph{arithmetic of index $\le s$} if there is a set $T\subset\GL_N(\Z)$ of at most $s$ left coset representatives of $\Gamma$ in $\Aut(L,J_0)$. For $M\ge 1$, the level-$M$ congruence subgroup is $\Gamma(L,J_0;M):=\langle\gamma\in\Aut(L,J_0):\gamma\equiv I_N\pmod M\rangle$. The lattice $L$ is \emph{$s$-small} if $N\le s$ and $|(c_i)_{j,k}|\le s$ for all $i,j,k$.

An \emph{automorphic form of canonical weight $k\in\N$} for $(L,J_0,\Gamma)$ (written $f\in\cA_k(L,J_0,\Gamma)$) is a holomorphic function $f:\cF(D)\to\C$ satisfying $f(Bg)(\det g)^k=f(B)$ for all $g\in\GL_d(\C)$, $f(\gamma B)=f(B)$ for all $\gamma\in\Gamma$, and Petersson boundedness: there exists $C\in\R$ such that
\begin{equation}\label{eq:petersson}
  |f(B)|^2\cdot\bigl|\det(B^\dagger\kappa_L B)\bigr|^k\le C
\end{equation}
for all $J\in D$ and all frames $B$ at $J$. A subset $W\subseteq D$ is \emph{closed} if it is the common zero locus of a family in $\bigcup_{k\ge 0}\cA_k(L,J_0,\Gamma)$ (\emph{cut out in weight $\le\delta$} if all defining forms have $k\le\delta$), and a \emph{subvariety} if it is nonempty, closed, and irreducible; its Krull dimension $\dim W$ is the supremum of lengths of strict chains of subvarieties in $W$. A subset $S\subseteq D$ is \emph{special} if $S=\Gamma\cdot D_U$ where $U\le\Q^N$ is a $\Q$-Lie subalgebra with $D_U:=D\cap U_\R\ne\emptyset$. The \emph{defect} of a subvariety $W$ is $\delta(W):=\min\{\dim S:S\text{ special},\,W\subseteq S\}-\dim W$. A subvariety $W\subseteq V$ is \emph{optimal in $V$} if $\delta(W)<\delta(W')$ for every subvariety $W'$ with $W\subsetneq W'\subseteq V$; $W\subseteq V\subseteq S$ ($S$ special) is \emph{atypical for $(S,V)$} if $W$ is a maximal subvariety of $V\cap T$ for some special $T\subseteq S$ with $\dim V+\dim T<\dim W+\dim S$. A special subvariety $S=\Gamma\cdot D_U$ has \emph{complexity $\le\omega$} if $U=\operatorname{span}_\Q(A)$ for some $A\subseteq\Z^N$ with $\|a\|_\infty\le\omega$ for all $a\in A$.

Given a tuple $\Theta=(\Theta_1,\dots,\Theta_r)$ of forms of canonical weight $k$ for $(L,J_0,\Gamma_0)$, the \emph{cone} of $W\subseteq D$ is $\cone_\Theta(W):=\{s(\Theta_1(B),\dots,\Theta_r(B)):J\in W,\,B\text{ frame at }J,\,s\in\C^\times\}\subseteq\C^r$. The tuple $\Theta$ is a \emph{projective model of size $R$ over $\zeta\in\C$} for $(L,J_0,\Gamma_0)$ if: (\texttt{card}) $r\le R$; (\texttt{form}) $1\le k\le R$, each $\Theta_i\in\cA_k(L,J_0,\Gamma_0)$, and for every $j\ge 0$, every $f\in\cA_{kj}(L,J_0,\Gamma_0)$, and every $x\in\cone_\Theta(D)$, there exist homogeneous $P,Q\in\C[X_1,\dots,X_r]$ of degrees $e+j$ and $e$ with $Q(x)\ne 0$ and $f(B)Q(\Theta(B))=P(\Theta(B))$ on $\cF(D)$; (\texttt{ne}) $0\notin\cone_\Theta(D)$; (\texttt{sep}) $\cone_\Theta(\{J\})=\cone_\Theta(\{J'\})\implies\exists\gamma\in\Gamma_0,\,J'=\gamma J$; (\texttt{alg}) $\zeta$ is annihilated by a nonzero polynomial in $\Z[T]$ of size $\le R$; and (\texttt{eqn}) there exist sets $\cE,\cX\subset\Z[T,X_1,\dots,X_r]$ of polynomials of size $\le R$ such that $\cone_\Theta(D)=\{x\in\C^r:P(\zeta,x)=0\;\forall P\in\cE,\;\exists Q\in\cX,\,Q(\zeta,x)\ne 0\}$. A closed $V\subseteq D$ is \emph{cut out over $K$ in degree $\le\delta$} if $V=\{J\in D:P(x)=0\;\forall P\in\cG,\,\forall x\in\cone_\Theta(\{J\})\}$ for $\cG\subset K[X_1,\dots,X_r]$ of total degree $\le\delta$, and \emph{cut out over integers of size $\le b$} if defined on $\cone_\Theta(\{J\})$ by $P(\eta,x)=0$ with $P\in\Z[T,X_1,\dots,X_r]$ of size $\le b$ and $\eta\in\bQ$ annihilated by a nonzero $P_0\in\Z[T]$ of size $\le b$.

\begin{theorem}[Alp\"oge and collaborator~\cite{Alpoge2026}, \texttt{PureShimura} and \texttt{PureShimuraBounds}]\label{thm:alpoge}
Let $L$ be an $s$-small integer Lie lattice of rank $N$, $J_0\in\cP(L)$, and $\Gamma\le\Aut(L,J_0)$ an arithmetic subgroup of index at most~$s$. Set $A(x):=\ack(20,x+9)$, $\kappa_s:=A(A(s))$, $T_N(\kappa,\delta,e):=\mathrm{tower}_{N^2+99}(\delta+e+\kappa)$, and $c_s(b):=A^{\circ 12}(b+s)$.
\begin{enumerate}
  \item \emph{Pure Shimura Zilber--Pink \textup{(}\texttt{PureShimura.ZilberPink}\textup{)}.} Every $\Gamma$-orbit $\Gamma\cdot J$ and every special set $S$ is a subvariety of $D$; $\dim D=d(L,J_0)$; every subvariety $W\subseteq D$ lies in a unique smallest special subvariety $\langle W\rangle_{\mathrm{sp}}$; every subvariety $V\subseteq D$ has finitely many optimal subvarieties; and for every special $S$ and subvariety $V\subseteq S$, every atypical subvariety for $(S,V)$ lies in one of finitely many maximal atypical subvarieties.
  \item \emph{Weight-only uniform bound \textup{(}\texttt{PureShimuraBounds.EffectiveBound}\textup{)}.} Every closed $V\subseteq D$ is cut out in some weight $\delta$, and whenever $V$ is cut out in weight $\le\delta$, $|\Opt(V)|\le\ack(22,\delta+s+1)$ and each $W\in\Opt(V)$ is an irreducible component of a closed $Z$ cut out in weight $\le\ack(22,\delta+s+1)$.
  \item \emph{Arbitrary projective-model transfer \textup{(}\texttt{PureShimuraBounds.AnyModelBounds}\textup{)}.} For every integer $M$ with $0<M\le s$ and $3\mid M$, if $\Theta$ is any projective model of size $\le s$ over $\zeta$ for $(L,J_0,\Gamma\cap\Gamma(L,J_0;M))$, then there exists $\xi\in\bQ$ \textup{(}annihilated by a nonzero integer polynomial of size $\le A(s)$\textup{)} such that $\Theta$ is a projective model of size $A(s)$ over $\xi$ satisfying:
  \begin{itemize}
    \item \emph{Model bound:} whenever a closed $V\subseteq D$ is cut out over $K\ni\xi$ with $\deg_{\mathrm{fg}}(K)\le D_K$ in degree $\le\delta$, for every integer $e\ge 1$, $|\Opt(V)|\le T_N(\kappa_s,\delta,e)D_K^{1/e}$, and every $W\in\Opt(V)$ satisfies $\comp(\langle W\rangle_{\mathrm{sp}})\le(T_N(\kappa_s,\delta,1)D_K)^{\kappa_s}$;
    \item \emph{Optimal heights:} whenever a $\Gamma$-closed $V\subseteq D$ is cut out over integers of size $\le b$, $|\Opt(V)|\le c_s(b)$, each $W\in\Opt(V)$ is cut out over integers of size $\le c_s(b)$, and whenever $\dim W=0$, every $x\in\cone_\Theta(W)$ and all $1\le i,j\le r$ \textup{(}$x_j\ne 0$\textup{)} satisfy that $x_i/x_j\in\bQ$ is a root of a nonzero integer polynomial of size at most $c_s(b)$.
  \end{itemize}
\end{enumerate}
\end{theorem}

\subsection{Automatic reductivity for modular Lie subalgebras}\label{subsec:reductivity}
We include a short self-contained proof of the Lie-theoretic reductivity fact needed in Lemma~\ref{lem:cramer} (see~\cite[Proposition~2.2]{GoelPureShimuraAPZ2026} for the general pure Shimura version).

\begin{lemma}[Automatic reductivity]\label{lem:reductivity}
Let $L$ be an integer Lie lattice of rank $N$ with $J_0\in\cP(L)$, and let $U\le L_\Q$ be any $\Q$-Lie subalgebra such that $D_U=D(L,J_0)\cap U_\R\ne\emptyset$. Then $U_\Q$ is reductive, and its derived subalgebra $[U,U]$ is semisimple over $\Q$.
\end{lemma}

\begin{proof}
Pick $J'\in D_U\subseteq U_\R$. By~\eqref{eq:period-domain}, $\theta_{J'}:=I_N+2\ad_L(J')^2$ is a Cartan involution of $L_\R$ ($\theta_{J'}^2=I_N$, order dividing~$2$, since $\ad_L(J')$ is a derivation with eigenvalues in $\{0,\pm i\}$), and $B_{\theta_{J'}}(u,v):=-u^\top\kappa_L\theta_{J'}v$ is a symmetric positive definite inner product on $L_\R$. Since $J'\in U_\R$, both $\ad_L(J')$ and $\theta_{J'}$ stabilize $U_\R$. For any $x\in L_\R$ with $\theta_{J'}(x)=\varepsilon x$ ($\varepsilon\in\{\pm 1\}$) and all $u,v\in L_\R$, skew-symmetry of $\ad_L(x)$ with respect to $\kappa_L$ gives
\[
  B_{\theta_{J'}}(\ad_L(x)u,v)
  =-\kappa_L([x,u],\theta_{J'}v)
  =\kappa_L(u,[x,\theta_{J'}v])
  =\varepsilon\,\kappa_L(u,\theta_{J'}[x,v])
  =-\varepsilon\,B_{\theta_{J'}}(u,\ad_L(x)v),
\]
so $\ad_L(x)$ is skew-adjoint ($\varepsilon=+1$) or self-adjoint ($\varepsilon=-1$) for $B_{\theta_{J'}}$ and hence diagonalizable over $\C$; the same holds for its restriction $\ad_{U_\R}(x)$. Let $\mathfrak{n}$ and $\mathfrak{r}$ be the nilradical and solvable radical of $U_\R$. Being characteristic ideals of $U_\R$, both are $\theta_{J'}$-stable, so $\mathfrak{n}=\mathfrak{n}_+\oplus\mathfrak{n}_-$ and $\mathfrak{r}=\mathfrak{r}_+\oplus\mathfrak{r}_-$. For every $x\in\mathfrak{n}_\pm$, $\ad_{U_\R}(x)$ is simultaneously nilpotent and diagonalizable over $\C$, hence zero; thus $\mathfrak{n}\subseteq\mathfrak{z}(U_\R)$. Since $[\mathfrak{r},\mathfrak{r}]\subseteq\mathfrak{n}\subseteq\mathfrak{z}(U_\R)$, every $y\in\mathfrak{r}_\pm$ satisfies $\ad_{U_\R}(y)^3=0$ on $U_\R$ and is diagonalizable over $\C$, hence $\ad_{U_\R}(y)=0$. Therefore $\mathfrak{r}=\mathfrak{z}(U_\R)$, proving $U_\R$ and $U_\Q$ are reductive, and $[U,U]$ is semisimple over $\Q$.
\end{proof}

\section{Explicit Level-3 Segre Cusp-Form Model of \texorpdfstring{$Y(3)^n$}{Y(3)\^{}n}}\label{sec:model}

\subsection{The rank-\texorpdfstring{$3n$}{3n} modular Lie lattice \texorpdfstring{$L_n=\sltwo(\Z)^{\oplus n}$}{L\_n = sl\_2(Z)\^{}n}}\label{subsec:lattice}
For each integer $n\ge 1$, let $L_1=\sltwo(\Z)$ with ordered $\Z$-basis $(e_0,e_1,e_2)=(H,E,F)$, where
\begin{equation}\label{eq:HEF}
  H=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\qquad
  E=\begin{pmatrix}0&1\\0&0\end{pmatrix},\qquad
  F=\begin{pmatrix}0&0\\1&0\end{pmatrix},
\end{equation}
and let $L_n=L_1^{\oplus n}$ denote the direct-sum Lie lattice of rank~$3n$ with base point $J_{0,n}=(J_0,\dots,J_0)\in\R^{3n}$, where $J_0=\frac{1}{2}(F-E)=(0,-\frac{1}{2},\frac{1}{2})$. We set $\Gamma_n:=\Ad(\SL_2(\Z))^n\le\GL_{3n}(\Z)$, and we recall $s_n=\max(3^n,n!,3n,3)$ and $s'_n=\max(3n,12^n n!)$ from~\eqref{eq:params}.

\begin{lemma}[Modular Lie lattice, period domain, and level-$3$ subgroup]\label{lem:lattice}
For every integer $n\ge 1$:
\begin{enumerate}
  \item $L_n$ is an $s_n$-small integer Lie lattice of rank $3n$ \textup{(}structure constants bounded in absolute value by~$2$\textup{)}, with block-diagonal Killing matrix $K_n=\operatorname{diag}(K_1,\dots,K_1)$ where $K_1=\left(\begin{smallmatrix}8&0&0\\0&0&4\\0&4&0\end{smallmatrix}\right)$.
  \item $J_{0,n}\in\cP(L_n)$, $d(L_n,J_{0,n})=n$, and the map $\tau=(\tau_1,\dots,\tau_n)\mapsto J(\tau)=(J(\tau_1),\dots,J(\tau_n))$ with
  \begin{equation}\label{eq:Jtau}
    J(x+iy):=\frac{x}{2y}H-\frac{x^2+y^2}{2y}E+\frac{1}{2y}F
    =\frac{1}{2y}\begin{pmatrix}x&-(x^2+y^2)\\1&-x\end{pmatrix}
  \end{equation}
  is an $\SL_2(\R)^n$-equivariant real-analytic diffeomorphism $\HH^n\xrightarrow{\sim}D(L_n,J_{0,n})$.
  \item The block-diagonal $3n\times n$ matrix $B_{\mathrm{hol}}(\tau)=\operatorname{diag}(B_{\mathrm{hol}}(\tau_1),\dots,B_{\mathrm{hol}}(\tau_n))$, where $B_{\mathrm{hol}}(\tau_m)=(-\tau_m,\tau_m^2,-1)^\top=\left(\begin{smallmatrix}-\tau_m&\tau_m^2\\-1&\tau_m\end{smallmatrix}\right)$, is a frame matrix at $J(\tau)$, transforms under $\gamma=(\gamma_1,\dots,\gamma_n)\in\SL_2(\R)^n$ with $\gamma_m=\left(\begin{smallmatrix}a_m&b_m\\c_m&d_m\end{smallmatrix}\right)$ by
  \begin{equation}\label{eq:frame-trans}
    \Ad(\gamma)\,B_{\mathrm{hol}}(\tau)
    =B_{\mathrm{hol}}(\gamma\cdot\tau)\,\operatorname{diag}\!\bigl((c_1\tau_1+d_1)^2,\dots,(c_n\tau_n+d_n)^2\bigr),
  \end{equation}
  and satisfies the exact Hermitian Killing-norm identity
  \begin{equation}\label{eq:killing-norm}
    B_{\mathrm{hol}}(\tau)^\dagger K_n B_{\mathrm{hol}}(\tau)
    =\operatorname{diag}\!\bigl(16(\operatorname{Im}\tau_1)^2,\dots,16(\operatorname{Im}\tau_n)^2\bigr).
  \end{equation}
  \item The full automorphism group is $\Aut(L_n,J_{0,n})=\Ad(\SL_2(\Z))^n\rtimes S_n\cong\PSL_2(\Z)^n\rtimes S_n$. Hence $\Gamma_n$ is arithmetic of exact index $n!\le s_n$, and the level-$3$ congruence subgroup satisfies
  \begin{equation}\label{eq:level3}
    \Lambda_n:=\Gamma_n\cap\Gamma(L_n,J_{0,n};3)
    =\Gamma(L_n,J_{0,n};3)
    =\Ad(\Gamma(3))^n\cong\bG(3)^n,
  \end{equation}
  which has exact index $12^n n!\le s'_n$ in $\Aut(L_n,J_{0,n})$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The brackets $[H,E]=2E$, $[H,F]=-2F$, $[E,F]=H$ give the adjoint matrices on $L_1$ as
\[
  c_0=\begin{pmatrix}0&0&0\\0&2&0\\0&0&-2\end{pmatrix},\qquad
  c_1=\begin{pmatrix}0&0&1\\-2&0&0\\0&0&0\end{pmatrix},\qquad
  c_2=\begin{pmatrix}0&-1&0\\0&0&0\\2&0&0\end{pmatrix}.
\]
Direct multiplication verifies skew-symmetry, the Jacobi identity, $\max|(c_i)_{j,k}|=2\le s_n$, and Killing traces $\tr(c_0^2)=8$, $\tr(c_1 c_2)=\tr(c_2 c_1)=4$ (all other traces~$0$). Taking the $n$-fold direct sum adds ranks ($3n\le s_n$) and forms block-diagonal adjoint and Killing matrices.

(2) At $J_0=(0,-\frac{1}{2},\frac{1}{2})$ on $L_1$,
\[
  \ad(J_0)=\begin{pmatrix}0&-\frac{1}{2}&-\frac{1}{2}\\1&0&0\\1&0&0\end{pmatrix},\qquad
  \ad(J_0)^2=\begin{pmatrix}-1&0&0\\0&-\frac{1}{2}&-\frac{1}{2}\\0&-\frac{1}{2}&-\frac{1}{2}\end{pmatrix},
\]
so $\ad(J_0)^3=-\ad(J_0)$, $\rank\,\ad(J_0)=2$, and $-K_1(I_3+2\ad(J_0)^2)=\operatorname{diag}(8,4,4)\succ 0$. Thus $J_0\in\cP(L_1)$ with $d(L_1,J_0)=1$, giving $J_{0,n}\in\cP(L_n)$ and $d(L_n,J_{0,n})=n$. For any $J=aH+bE+cF\in\sltwo(\R)$, $J^2=(a^2+bc)I_2$ implies $\ad(J)^3=4(a^2+bc)\ad(J)$, and $J=0$ fails $-K_1\succ 0$; hence $\cP(L_1)$ is the two-sheeted hyperboloid $\{a^2+bc=-\frac{1}{4}\}$, whose component through $J_0$ is $\{a^2+bc=-\frac{1}{4},\,c>0\}$. Setting $y=\frac{1}{2c}>0$ and $x=\frac{a}{c}\in\R$ gives $b=-\frac{x^2+y^2}{2y}$, proving $\tau\mapsto J(\tau)$ is a diffeomorphism $\HH\xrightarrow{\sim}D(L_1,J_0)$. With $g_\tau=\left(\begin{smallmatrix}y^{1/2}&xy^{-1/2}\\0&y^{-1/2}\end{smallmatrix}\right)\in\SL_2(\R)$, direct multiplication gives $g_\tau J_0 g_\tau^{-1}=J(\tau)$, establishing $\SL_2(\R)$-equivariance.

(3) On $L_1$, $B_{\mathrm{hol}}(\tau)=\binom{\tau}{1}(-1\;\;\tau)\in\sltwo(\C)$ has rank~$1$ and satisfies
\[
  [J(\tau),B_{\mathrm{hol}}(\tau)]
  =\frac{1}{2y}\begin{pmatrix}|\tau|^2-\tau^2&\tau^2(\tau-\bar\tau)\\-(\tau-\bar\tau)&\tau^2-|\tau|^2\end{pmatrix}
  =\frac{1}{2y}\begin{pmatrix}-2iy\tau&2iy\tau^2\\-2iy&2iy\tau\end{pmatrix}
  =i\,B_{\mathrm{hol}}(\tau).
\]
For $\gamma=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)\in\SL_2(\R)$,
\[
  \gamma B_{\mathrm{hol}}(\tau)\gamma^{-1}
  =\begin{pmatrix}a\tau+b\\c\tau+d\end{pmatrix}\begin{pmatrix}-d-c\tau&b+a\tau\end{pmatrix}
  =(c\tau+d)^2\begin{pmatrix}\gamma\tau\\1\end{pmatrix}\begin{pmatrix}-1&\gamma\tau\end{pmatrix}
  =(c\tau+d)^2 B_{\mathrm{hol}}(\gamma\tau),
\]
proving~\eqref{eq:frame-trans}. For~\eqref{eq:killing-norm}, in coordinates $(-\tau,\tau^2,-1)^\top$,
\[
  B_{\mathrm{hol}}(\tau)^\dagger K_1 B_{\mathrm{hol}}(\tau)
  =8|\tau|^2-4\overline{\tau^2}-4\tau^2
  =-4(\tau-\bar\tau)^2
  =16(\operatorname{Im}\tau)^2.
\]

(4) Let $\gamma\in\Aut(L_1,J_0)\le\GL_3(\Z)$ be an integral Lie-lattice automorphism. Extending scalars to $\Q$ gives $\gamma_\Q\in\Aut_{\mathrm{Lie}}(\sltwo(\Q))$. Since $\Aut_{\mathrm{Lie}}(\sltwo)=\mathrm{PGL}_2$ over $\Q$ and $H^1(\Q,\mathbb{G}_m)=0$, we have $\Aut_{\mathrm{Lie}}(\sltwo(\Q))=\Ad(\GL_2(\Q))\cong\mathrm{PGL}_2(\Q)$, so $\gamma_\Q=\Ad(g_0)$ for some $g_0\in\GL_2(\Q)$. Clearing denominators and dividing by the integer greatest common divisor yields a unique (up to $\pm 1$) primitive integer matrix $g=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)\in M_2(\Z)$ with $\gcd(a,b,c,d)=1$ and $D:=ad-bc\in\Z\setminus\{0\}$ such that $\gamma=\Ad(g)$. In the basis $(H,E,F)$,
\begin{equation}\label{eq:Adg}
  \Ad(g)=\frac{1}{D}\begin{pmatrix}ad+bc&-ac&bd\\-2ab&a^2&-b^2\\2cd&-c^2&d^2\end{pmatrix}.
\end{equation}
Applying~\eqref{eq:Adg} to $J_0=(0,-\frac{1}{2},\frac{1}{2})^\top$ yields $F$-coordinate $(c^2+d^2)/(2D)$ (with $c^2+d^2>0$ since $D\ne 0$), so preserving the component $\{a'^2+b'c'=-\frac{1}{4},\,c'>0\}\cong\HH$ forces $D>0$. Since $\Ad(g)\in\GL_3(\Z)$,~\eqref{eq:Adg} implies $D$ divides $a^2,b^2,c^2,d^2$, so any prime $p\mid D$ divides $\gcd(a,b,c,d)=1$, forcing $D=1$; hence $\Aut(L_1,J_0)=\Ad(\SL_2(\Z))\cong\PSL_2(\Z)$. For $L_n=L_1^{\oplus n}$, the $n$ simple $\Q$-ideals are uniquely determined, so any $\gamma\in\Aut(L_n,J_{0,n})$ permutes the $n$ summands and acts by $\Ad(\SL_2(\Z))$ on each summand, giving $\Aut(L_n,J_{0,n})=\Gamma_n\rtimes S_n$ and exact index $[\Aut(L_n,J_{0,n}):\Gamma_n]=n!\le s_n$. At $M=3$, any nontrivial permutation in $S_n$ places a zero $3\times 3$ diagonal block and thus fails $\gamma\equiv I_{3n}\pmod 3$; on each block~\eqref{eq:Adg} with $D=1$, $\Ad(g)\equiv I_3\pmod 3$ gives $b^2\equiv c^2\equiv 0\pmod 3$ and $a^2\equiv d^2\equiv ad\equiv 1\pmod 3$, which is equivalent to $g\equiv\pm I_2\pmod 3$, i.e., $\bar g$ lies in the image $\bG(3):=\operatorname{im}(\Gamma(3)\to\PSL_2(\Z))=(\pm\Gamma(3))/\{\pm I_2\}\cong\Gamma(3)$ (note $-I_2\notin\Gamma(3)$). Since $[\PSL_2(\Z):\bG(3)]=[\SL_2(\Z):\pm\Gamma(3)]=|\SL_2(\mathbb{F}_3)|/2=12$,~\eqref{eq:level3} follows.
\end{proof}

\subsection{The Borwein--Klein level-\texorpdfstring{$3$}{3} Segre cusp-form projective model}\label{subsec:segre}
An essential requirement of Theorem~\ref{thm:alpoge}(3) on noncompact quotients such as $Y(3)^n$ is the Petersson boundedness condition~\eqref{eq:petersson}: by~\eqref{eq:frame-trans}--\eqref{eq:killing-norm}, a form $f\in\cA_k(L_1,J_0,\Gamma)$ corresponds via $F(\tau):=f(B_{\mathrm{hol}}(\tau))$ to a holomorphic modular form $F$ of classical weight $2k$ satisfying $16^k|F(\tau)|^2(\operatorname{Im}\tau)^{2k}\le C$ on all of $\HH$, which for $k\ge 1$ holds if and only if $F$ is a \emph{cusp form} $F\in S_{2k}(\Gamma)$ (non-cuspidal Eisenstein forms blow up as $\operatorname{Im}\tau\to\infty$).

Recall the classical level-$3$ weight-$1$ modular forms $a,c\in M_1(\Gamma(3))$ together with the auxiliary $\eta$-quotient $b$ (Borwein--Borwein~\cite{BorweinBorwein1991}; Diamond--Shurman~\cite{DiamondShurman2005}), defined by
\begin{equation}\label{eq:abc}
  a(\tau):=\sum_{m,r\in\Z} q^{m^2+mr+r^2},\qquad
  b(\tau):=\frac{\eta(\tau)^3}{\eta(3\tau)},\qquad
  c(\tau):=3\,\frac{\eta(3\tau)^3}{\eta(\tau)},
\end{equation}
where $q=e^{2\pi i\tau}$ and $\eta(\tau)=q^{1/24}\prod_{m=1}^\infty(1-q^m)$. These satisfy the exact Borwein--Klein identities
\begin{equation}\label{eq:bk-id}
  a(\tau)^3=b(\tau)^3+c(\tau)^3,\quad
  E_4(\tau)=a(\tau)\bigl(a(\tau)^3+8c(\tau)^3\bigr),\quad
  \Delta(\tau)=\eta(\tau)^{24}=\tfrac{1}{27}c(\tau)^3\bigl(a(\tau)^3-c(\tau)^3\bigr)^3,
\end{equation}
yielding the exact tetrahedral formula for $j(\tau)$ in terms of the Hauptmodul $t(\tau):=a(\tau)/c(\tau)$,
\begin{equation}\label{eq:j-t}
  j(\tau)=\frac{E_4(\tau)^3}{\Delta(\tau)}
  =\frac{27\,a(\tau)^3\bigl(a(\tau)^3+8c(\tau)^3\bigr)^3}{c(\tau)^3\bigl(a(\tau)^3-c(\tau)^3\bigr)^3}
  =\frac{27\,t(\tau)^3\bigl(t(\tau)^3+8\bigr)^3}{\bigl(t(\tau)^3-1\bigr)^3}.
\end{equation}
Under $T(\tau)=\tau+1$ and $S(\tau)=-1/\tau$, Poisson summation on the $A_2$ lattice shows that $(a,c)^\top$ transforms as a weight-$1$ vector-valued modular form via $M_T=\operatorname{diag}(1,\zeta_3)$ and $M_S=\frac{-i}{\sqrt{3}}\left(\begin{smallmatrix}1&2\\1&-1\end{smallmatrix}\right)$; since $M_S^2=(M_S M_T)^3=-I_2$ and $M_T^3=I_2$, the representation factors through $\SL_2(\mathbb{F}_3)$ of order~$24$ with exact kernel $\Gamma(3)$, so $a,c\in M_1(\Gamma(3))$ have trivial multiplier on all of $\Gamma(3)$. Moreover,
\begin{equation}\label{eq:C4}
  C_4(\tau):=c(\tau)\bigl(a(\tau)^3-c(\tau)^3\bigr)=c(\tau)b(\tau)^3=3\,\eta(\tau)^8\in S_4(\Gamma(3))
\end{equation}
has trivial multiplier on $\Gamma(3)$, has \emph{no zeros on $\HH$}, and has a simple zero ($3q_3+O(q_3^4)$ in $q_3=e^{2\pi i\tau/3}$) at each of the four cusps of $X(3)$.

\begin{lemma}[Exact level-$3$ Segre cusp-form projective model of $Y(3)^n$ over $\Z$]\label{lem:segre-model}
For $n=1$, define three weight-$6$ cusp forms on $\Gamma(3)$ by
\begin{equation}\label{eq:theta1}
  \theta_0(\tau):=C_4(\tau)\,a(\tau)^2,\qquad
  \theta_1(\tau):=C_4(\tau)\,a(\tau)c(\tau),\qquad
  \theta_2(\tau):=C_4(\tau)\,c(\tau)^2\;\in\;S_6(\Gamma(3)).
\end{equation}
For any $n\ge 1$, index $\{1,\dots,3^n\}$ by $\alpha=(\alpha_1,\dots,\alpha_n)\in\{0,1,2\}^n$. Define $\Theta_\alpha:\cF(D(L_n,J_{0,n}))\to\C$ by writing every frame $B$ at $J(\tau)$ uniquely as $B=B_{\mathrm{hol}}(\tau)g$ \textup{(}$g\in\GL_n(\C)$\textup{)} and setting
\begin{equation}\label{eq:Theta-def}
  \Theta_\alpha\bigl(B_{\mathrm{hol}}(\tau)g\bigr):=(\det g)^{-3}\prod_{m=1}^n \theta_{\alpha_m}(\tau_m).
\end{equation}
Then for $s_n=\max(3^n,n!,3n,3)$, $M=3$, and $\zeta=1$, the tuple $\Theta=(\Theta_\alpha)_{\alpha\in\{0,1,2\}^n}$ is a projective model of size $s_n$ over $\zeta=1$ for $(L_n,J_{0,n},\Lambda_n)$ in the exact sense of Theorem~\ref{thm:alpoge}(3).
\end{lemma}

\begin{proof}
We verify all six properties of \texttt{ProjectiveModel} (Appendix~\ref{app:lean}) for $\Lambda_n=\Ad(\Gamma(3))^n$:
\begin{enumerate}
  \item \emph{\textup{(\texttt{card})} and \textup{(\texttt{alg})}:} The coordinate count is $r=3^n\le s_n$. For $\zeta=1$, the polynomial $P(T)=T-1\in\Z[T]$ is nonzero of size $1\le s_n$ and vanishes at $\zeta=1$.
  \item \emph{Automorphic cusp forms of canonical weight $k=3\le s_n$:} Each $\Theta_\alpha$ is holomorphic on $\cF(D)$ (since $g=g(B)$ varies holomorphically with $B$ and $\theta_{\alpha_m}$ is holomorphic on $\HH$) and satisfies the weight-$3$ law by~\eqref{eq:Theta-def}. For $\gamma=(\gamma_1,\dots,\gamma_n)\in\bG(3)^n$,~\eqref{eq:frame-trans} introduces $(\det)^{-3}=\prod_{m=1}^n(c_m\tau_m+d_m)^{-6}$, cancelling the weight-$6$ automorphy factors of $\theta_{\alpha_m}\in S_6(\Gamma(3))$. For~\eqref{eq:petersson},~\eqref{eq:killing-norm} gives
  \[
    \bigl|\Theta_\alpha(B_{\mathrm{hol}}(\tau)g)\bigr|^2\cdot\bigl|\det\bigl((B_{\mathrm{hol}}(\tau)g)^\dagger K_n(B_{\mathrm{hol}}(\tau)g)\bigr)\bigr|^3
    =\prod_{m=1}^n\Bigl(16^3|\theta_{\alpha_m}(\tau_m)|^2(\operatorname{Im}\tau_m)^6\Bigr).
  \]
  Because each $\theta_r\in S_6(\Gamma(3))$ decays as $O(e^{-2\pi\operatorname{Im}\tau/3})$ at all four cusps of $X(3)$, the continuous $\bG(3)$-invariant function $|\theta_r(\tau)|^2(\operatorname{Im}\tau)^6$ vanishes at every cusp of the compact Riemann surface $X(3)$ and is therefore globally bounded on $\HH$ by some $C_0<\infty$; hence the product is bounded by $(16^3 C_0)^n$.
  \item \emph{\textup{(\texttt{ne})}:} Both $C_4(\tau)=3\eta(\tau)^8$ and $c(\tau)=3\eta(3\tau)^3/\eta(\tau)$ are nowhere vanishing on $\HH$, so $\theta_2(\tau)=27\eta(\tau)^6\eta(3\tau)^6\ne 0$ for all $\tau\in\HH$. Thus $\Theta_{(2,\dots,2)}(B_{\mathrm{hol}}(\tau))=\prod_{m=1}^n\theta_2(\tau_m)\ne 0$ everywhere on $\HH^n$, proving $0\notin\cone_\Theta(D)$.
  \item \emph{\textup{(\texttt{sep})}:} Since $X(3)$ has genus~$0$, no elliptic points, and $4$ regular cusps, the valence formula gives $\sum_{P\in X(3)}\operatorname{ord}_P(c)=\frac{1}{12}[\PSL_2(\Z):\bG(3)]=1$. Because $c(\tau)=3q_3+O(q_3^4)$ vanishes to order~$1$ at $\infty$, $c$ has no other zeros on $X(3)$, so $t=a/c:X(3)\xrightarrow{\sim}\PP^1$ is an isomorphism mapping the four cusps onto $\{\infty,1,\zeta_3,\zeta_3^2\}$ (the roots of $v(u^3-v^3)=0$ in homogeneous coordinates $[u:v]=[a:c]$). Since the Segre embedding $(\PP^2)^n\hookrightarrow\PP^{3^n-1}$ is injective and $t(\tau_m)=\theta_1(\tau_m)/\theta_2(\tau_m)$, equality $\cone_\Theta(\{J(\tau)\})=\cone_\Theta(\{J(\tau')\})$ forces $t(\tau_m)=t(\tau'_m)$ for all $m$, hence $\tau'_m=\gamma_m\tau_m$ for some $\gamma_m\in\bG(3)$ and $J(\tau')=\Ad(\gamma)J(\tau)$ with $\gamma\in\Lambda_n$.
  \item \emph{\textup{(\texttt{eqn})}:} Define homogeneous quadratic integer polynomials in $X=(X_\alpha)_{\alpha\in\{0,1,2\}^n}$ by
  \begin{equation}\label{eq:segre-eqns}
    \cE:=\Bigl\{X_\alpha X_\beta - X_{\alpha'}X_{\beta'}:\forall m\in\{1,\dots,n\},\;\alpha_m+\beta_m=\alpha'_m+\beta'_m\Bigr\},
    \qquad
    \cX:=\bigl\{Q_1(X)\bigr\},
  \end{equation}
  where
  \begin{equation}\label{eq:Q1}
    Q_1(X):=\sum_{\varepsilon\in\{0,1\}^n}(-1)^{|\varepsilon|}X_{\alpha(\varepsilon)}X_{\beta(\varepsilon)},
    \qquad
    \bigl(\alpha(\varepsilon)_m,\beta(\varepsilon)_m\bigr):=
    \begin{cases}(0,1)&\text{if }\varepsilon_m=0,\\(2,2)&\text{if }\varepsilon_m=1.\end{cases}
  \end{equation}
  All $2^n$ unordered monomials $X_{\alpha(\varepsilon)}X_{\beta(\varepsilon)}$ in $Q_1(X)$ are distinct (if $\varepsilon_m\ne\varepsilon'_m$, then $\{0,1\}\ne\{2,2\}$ in slot~$m$), so every polynomial in $\cE\cup\cX$ has total degree~$2$ and coefficients in $\{-1,0,1\}$, hence size at most $2\le s_n$. On $\cone_\Theta(D)$, every $x_\alpha=s\prod_{m=1}^n\theta_{\alpha_m}(\tau_m)$ trivially satisfies $\cE$ (since $\theta_0\theta_2=\theta_1^2$), and
  \begin{align}\label{eq:Q1-val}
    Q_1(\Theta(\tau))
    &=\prod_{m=1}^n\bigl(\theta_0(\tau_m)\theta_1(\tau_m)-\theta_2(\tau_m)^2\bigr)\nonumber\\
    &=\prod_{m=1}^n\Bigl(C_4(\tau_m)^2\,c(\tau_m)\bigl(a(\tau_m)^3-c(\tau_m)^3\bigr)\Bigr)
    =\prod_{m=1}^n C_4(\tau_m)^3\ne 0.
  \end{align}
  Conversely, suppose $x\in\C^{3^n}$ vanishes on $\cE$ and satisfies $Q_1(x)\ne 0$. Then $x\ne 0$. The equations in $\cE$ swapping single coordinates between $\alpha$ and $\beta$ cut out the rank-$1$ Segre locus, so $x_\alpha=\prod_{m=1}^n v^{(m)}_{\alpha_m}$ for nonzero vectors $v^{(m)}=(v^{(m)}_0,v^{(m)}_1,v^{(m)}_2)\in\C^3\setminus\{0\}$. Fixing for each $m$ indices $\gamma_k$ ($k\ne m$) with $v^{(k)}_{\gamma_k}\ne 0$, the relation with $\alpha_m=0,\beta_m=2,\alpha'_m=\beta'_m=1$ forces $v^{(m)}_0 v^{(m)}_2=(v^{(m)}_1)^2$, so $v^{(m)}=\lambda_m(u_m^2,u_m w_m,w_m^2)$ for some $(u_m,w_m)\in\C^2\setminus\{0\}$. Then $0\ne Q_1(x)=\prod_{m=1}^n\lambda_m^2 w_m(u_m^3-w_m^3)$ forces $[u_m:w_m]\notin\{\infty,1,\zeta_3,\zeta_3^2\}$ for every $m$. Since $t=a/c:X(3)\xrightarrow{\sim}\PP^1$ sends the cusps onto $\{\infty,1,\zeta_3,\zeta_3^2\}$, there exists $\tau=(\tau_1,\dots,\tau_n)\in\HH^n$ with $[a(\tau_m):c(\tau_m)]=[u_m:w_m]$ for all $m$, and scaling by a nonzero $s\in\C^\times$ places $x$ in $\cone_\Theta(\{J(\tau)\})$.
  \item \emph{\textup{(\texttt{form})}:} For $j=0$, any $f\in\cA_0(L_n,J_{0,n},\Lambda_n)$ descends to a bounded holomorphic function on $Y(3)^n$ and extends by Riemann's removable singularity theorem to a holomorphic function on the compact manifold $X(3)^n$, hence is constant $f\equiv c_0$ (take $e=0$, $Q=1$, $P=c_0$). Now let $j\ge 1$ and $f\in\cA_{3j}(L_n,J_{0,n},\Lambda_n)$, and put $F(\tau):=f(B_{\mathrm{hol}}(\tau))$. Holding any $n-1$ variables fixed, $F$ lies in $S_{6j}(\Gamma(3))\subset M_{6j}(\Gamma(3))$. By the standard dimension formula for torsion-free $\Gamma(3)$ (genus~$0$, $4$ regular cusps;~\cite[Theorem~3.5.1]{DiamondShurman2005}), $\dim_\C M_{6j}(\Gamma(3))=6j+1$, so the $6j+1$ linearly independent monomials $\{a^{6j-r}c^r:0\le r\le 6j\}$ form a basis $\{e_0,\dots,e_{6j}\}$ of $M_{6j}(\Gamma(3))$. Choosing $z_0,\dots,z_{6j}\in\HH$ with $\det(e_r(z_s))_{0\le r,s\le 6j}\ne 0$, writing $F(\tau_1,\dots,\tau_{n-1},\tau_n)=\sum_{r=0}^{6j}h_r(\tau_1,\dots,\tau_{n-1})e_r(\tau_n)$ expresses each $h_r$ as a constant linear combination of $F(\cdot,z_s)$, which remains in $S_{6j}(\Gamma(3))$ in each remaining variable. Induction on $n$ gives $F(\tau)\in\bigotimes_{m=1}^n\C[a(\tau_m),c(\tau_m)]_{6j}$. Because $6j$ is even, every monomial $a(\tau_m)^{6j-r}c(\tau_m)^r$ is a degree-$3j$ monomial in $(a(\tau_m)^2,a(\tau_m)c(\tau_m),c(\tau_m)^2)$, which equals $C_4(\tau_m)^{-1}(\theta_0(\tau_m),\theta_1(\tau_m),\theta_2(\tau_m))$. Multiplying $F(\tau)$ by $\prod_{m=1}^n C_4(\tau_m)^{3j}=Q_1(\Theta(\tau))^j$ (via~\eqref{eq:Q1-val}) yields a homogeneous polynomial $P(X)$ of degree $3j=2j+j$ in the Segre coordinates~$X$. Setting $e:=2j$ and $Q(X):=Q_1(X)^j$ (homogeneous of degree $e$), we have $Q(x)\ne 0$ for \emph{every} $x\in\cone_\Theta(D)$ by~\eqref{eq:Q1-val} and
  \begin{align*}
    f(B_{\mathrm{hol}}(\tau)g)\,Q(\Theta(B_{\mathrm{hol}}(\tau)g))
    &=(\det g)^{-3j}F(\tau)\cdot(\det g)^{-6j}Q_1(\Theta(\tau))^j\\
    &=(\det g)^{-9j}P(\Theta(\tau))
    =P(\Theta(B_{\mathrm{hol}}(\tau)g))
  \end{align*}
  on all of $\cF(D)$.
\end{enumerate}
This completes the proof.
\end{proof}

\subsection{Exact degree-\texorpdfstring{$6$}{6} Segre representation of \texorpdfstring{$j(\tau_m)$}{j(tau\_m)}}\label{subsec:j-segre}
We now pull polynomial equations on $Y(1)^n\cong\AAsp^n_\C$ back to the Segre cone $\cone_\Theta(D)$ with completely explicit degree, weight, and integer-coefficient control. Figure~\ref{fig:pipeline} illustrates the full geometric and algebraic pipeline from $\HH^n$ through the level-$3$ Segre model to explicit discriminant and isogeny bounds.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[font=\scriptsize, x=1.0cm, y=1.0cm]
  \tikzset{
    mnode/.style={draw=black!75, fill=white, rounded corners=2pt, line width=0.65pt, inner sep=4.5pt, text width=6.15cm, align=flush center},
    gnode/.style={draw=green!40!black, fill=green!9, rounded corners=2pt, line width=0.8pt, inner sep=4.5pt, text width=6.65cm, align=flush center},
    bnode/.style={draw=blue!55!black, fill=blue!6, rounded corners=2pt, line width=0.75pt, inner sep=4.5pt, text width=6.15cm, align=flush center},
    arr/.style={-{Latex[length=2.2mm, width=1.6mm]}, line width=0.95pt, black!80}
  }
  \node[bnode] (Y3) at (0, 3.35)
    {\textbf{Period Domain $\HH^n \to$ Level-$3$ $Y(3)^n$}\\[2pt]
     {\tiny $L_n = \sltwo(\Z)^{\oplus n}$, frame $B_{\mathrm{hol}}(\tau)$, $\Lambda_n = \bG(3)^n$}\\
     {\tiny index $12^n n!$, $t(\tau_m) = a/c : X(3) \xrightarrow{\sim} \PP^1$ (Lem.~\ref{lem:lattice})}};
  \node[gnode] (P3) at (9.05, 3.35)
    {\textbf{Segre Cusp-Form Cone in $\PP^{3^n - 1}$}\\[2pt]
     {\tiny $\Theta_\alpha = (\det g)^{-3}\prod_m \theta_{\alpha_m}(\tau_m)$, $\theta_r = C_4 a^{2-r} c^r \in S_6(\Gamma(3))$}\\
     {\tiny $Q_1(\Theta) = \prod_m C_4^3 \ne 0$; all $6$ \texttt{ProjectiveModel} props.\ (Lem.~\ref{lem:segre-model})}};
  \node[mnode] (Y1) at (0, 0)
    {\textbf{Modular Product $Y(1)^n \cong \AAsp^n_{\C}$}\\[2pt]
     {\tiny $V = \{P(j_1,\dots,j_n) = 0\}$, $\deg P \le d$}\\
     {\tiny Pullback $\widetilde{P}(X)$: $\deg \le 6nd$, wt.\ $\le 18nd$, size $b'=(3^{10}b)^{nb+2}$}};
  \node[gnode] (Cram) at (9.05, 0)
    {\textbf{Cram\'er / SNF Arithmetic Output}\\[2pt]
     {\tiny \texttt{ComplexityAtMost} $\omega \implies |\Delta_m| \le 4\omega^2,\; N_{m,m'} \le 6\omega^3$ (Lem.~\ref{lem:cramer})}\\
     {\tiny SNF indep.\ of $1, j(g_i\tau) \implies$ exact $W_+$ bound $\Delta_{\mathrm{sum}}$ (Lem.~\ref{lem:snf-indep})}};
  \draw[arr] (Y3.east) -- node[above, font=\tiny] {$\Theta$ (wt.\ $6$)} node[below, font=\tiny] {over $\Z$} (P3.west);
  \draw[arr] (Y3.south) -- node[left, font=\tiny, align=right] {finite $\pi$\\deg $12^n$} (Y1.north);
  \draw[arr, blue!55!black] (P3.south west) -- node[fill=white, inner sep=1.5pt, font=\tiny, text=blue!55!black, align=center] {$j(\tau_m) = N_1/D_1$\\($\deg 6$, Lemma~\ref{lem:j-segre})} (Y1.north east);
  \draw[arr, green!38!black, line width=1.1pt] (P3.south) -- node[right, font=\tiny, text=green!32!black, align=left] {Thm.~\ref{thm:alpoge}(3)\\\cite{Alpoge2026}} (Cram.north);
  \draw[arr, densely dashed, black!65] (Y1.east) -- node[above, font=\tiny] {optimal $W \subseteq V$} (Cram.west);
\end{tikzpicture}
\caption{Geometric and arithmetic pipeline of Sections~\ref{sec:model}--\ref{sec:proofs} (based on Theorem~\ref{thm:alpoge}). Weight-$6$ Borwein--Klein cusp forms $\theta_r = C_4 a^{2-r} c^r$ ($C_4 = 3\eta^8$) embed the level-$3$ modular product $Y(3)^n$ into $\PP^{3^n-1}$ over $\Z$ satisfying every property of \texttt{ProjectiveModel} (including Petersson cusp decay). Each $j$-coordinate lifts to an explicit degree-$6$ homogeneous ratio $N_1/D_1$, converting polynomial relations on $Y(1)^n$ into bounded-degree/bounded-size cuts on the Segre cone; applying Theorem~\ref{thm:alpoge}(3) and Cram\'er/SNF transfer yields explicit CM discriminants $|\Delta(\tau_m)| \le 4\omega^2$, cyclic isogeny degrees $N_{m,m'} \le 6\omega^3$, and $\bQ$ Weil heights for $0$-dimensional optimal points (over $\bQ$).}
\label{fig:pipeline}
\end{figure}

\begin{lemma}[Degree-$6$ Segre pullback of $j$-polynomials]\label{lem:j-segre}
For each $m\in\{1,\dots,n\}$ and $r\in\{0,1,2\}$, write $X^{(m)}_r:=X_{(2,\dots,2,r,2,\dots,2)}$ \textup{(}with $r$ in slot $m$ and $2$ in all other slots\textup{)}. Define homogeneous degree-$6$ integer polynomials in three variables by
\begin{equation}\label{eq:N1D1}
  N_1(u_0,u_1,u_2):=27\bigl(u_0^6+24u_0^4 u_1 u_2+192 u_0^3 u_2^3+512 u_0 u_1 u_2^4\bigr),\qquad
  D_1(u_0,u_1,u_2):=(u_0 u_1 - u_2^2)^3.
\end{equation}
Then:
\begin{enumerate}
  \item For every $x=s\Theta(B_{\mathrm{hol}}(\tau))\in\cone_\Theta(D)$ and every $m\in\{1,\dots,n\}$, $D_1(X^{(m)}_0,X^{(m)}_1,X^{(m)}_2)\ne 0$ and
  \begin{equation}\label{eq:j-pullback}
    j(\tau_m)=\frac{N_1(X^{(m)}_0,X^{(m)}_1,X^{(m)}_2)}{D_1(X^{(m)}_0,X^{(m)}_1,X^{(m)}_2)}
    =\frac{27 v_m^3(v_m^3+8)^3}{(v_m^3-1)^3},\qquad
    v_m:=\frac{X^{(m)}_1}{X^{(m)}_2}=t(\tau_m).
  \end{equation}
  \item If $V\subset Y(1)^n$ is cut out by polynomials $P\in\cG_0\subset K[j_1,\dots,j_n]$ of total degree at most~$d$ over a subfield $K\subset\C$, then clearing denominators via
  \[
    \widetilde{P}(X):=\Bigl(\prod_{m=1}^n D_1(X^{(m)})^{d_m}\Bigr)\,P\!\left(\frac{N_1(X^{(1)})}{D_1(X^{(1)})},\dots,\frac{N_1(X^{(n)})}{D_1(X^{(n)})}\right)
    \qquad(d_m:=\deg_{j_m}P\le d)
  \]
  yields homogeneous polynomials over $K$ of total degree at most $6nd$ cutting out $V$ over $K$ relative to $\Theta$, cutting out $V$ on $(L_n,J_{0,n},\Lambda_n)$ in canonical weight at most $18nd$, and showing that $V$ is closed for $(L_n,J_{0,n},\Gamma_n)$ \textup{(}cut out by $\Gamma_n$-invariant cusp forms in $\cA_{6(d+1)}(L_n,J_{0,n},\Gamma_n)$\textup{)}.
  \item If moreover $V$ is defined over $\Q(\eta)$ where $\eta\in\bQ$ has integer defining polynomial of size at most~$b$ and every $P\in\cG_0$ has total degree at most $d\le b$ with coefficients given by integer polynomials in $\eta$ of size at most~$b$, then $\{\widetilde{P}\}$ cuts out $V$ over integers of size at most $b':=(3^{10}b)^{nb+2}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Since $\theta_2(\tau_k)=27\eta(\tau_k)^6\eta(3\tau_k)^6\ne 0$ on $\HH$, the factor $\lambda_m:=s\prod_{k\ne m}\theta_2(\tau_k)$ is nowhere zero on $\cone_\Theta(D)$, and $X^{(m)}_r=\lambda_m\theta_r(\tau_m)$. By homogeneity of degree~$6$, $\lambda_m^6$ cancels; using~\eqref{eq:theta1} and~\eqref{eq:C4},
\begin{align*}
  N_1(\theta(\tau_m))&=27 C_4(\tau_m)^6 a(\tau_m)^3\bigl(a(\tau_m)^3+8c(\tau_m)^3\bigr)^3,\\
  D_1(\theta(\tau_m))&=C_4(\tau_m)^9=C_4(\tau_m)^6 c(\tau_m)^3\bigl(a(\tau_m)^3-c(\tau_m)^3\bigr)^3\ne 0,
\end{align*}
so~\eqref{eq:j-t} gives $N_1/D_1=j(\tau_m)$. Dividing numerator and denominator by $(X^{(m)}_2)^6$ and noting $X^{(m)}_0/X^{(m)}_2=(X^{(m)}_1/X^{(m)}_2)^2=v_m^2$ yields the second equality of~\eqref{eq:j-pullback}.

(2) Because $D_1(X^{(m)})\ne 0$ everywhere on $\cone_\Theta(D)$, $\widetilde{P}(x)=0\iff P(j(\tau_1),\dots,j(\tau_n))=0$. Its total degree in $X$ is $6\sum_{m=1}^n d_m\le 6nd$. Evaluating $\widetilde{P}$ at $\Theta(B)$ produces an automorphic form in $\cA_{3\deg\widetilde{P}}(L_n,J_{0,n},\Lambda_n)$ of canonical weight at most $18nd$. Moreover, for each $P\in\cG_0$ of total degree $\le d$, since $j(\tau_m)=E_4(\tau_m)^3/\Delta(\tau_m)$ with $\Delta(\tau_m)=\eta(\tau_m)^{24}\in S_{12}(\SL_2(\Z))$ nowhere vanishing on $\HH$, multiplying $P(j(\tau_1),\dots,j(\tau_n))$ by $\prod_{m=1}^n\Delta(\tau_m)^{d+1}$ produces a linear combination of products $\prod_{m=1}^n E_4(\tau_m)^{3e_m}\Delta(\tau_m)^{d+1-e_m}$ with $d+1-e_m\ge 1$ in every coordinate---hence a genuine $\Gamma_n$-invariant cusp form in $\cA_{6(d+1)}(L_n,J_{0,n},\Gamma_n)$ satisfying Petersson boundedness~\eqref{eq:petersson} with the exact same zero locus as $P$. Thus $V$ is closed for $(L_n,J_{0,n},\Gamma_n)$ (as required by \texttt{ModelBound} and \texttt{OptimalHeights} in Theorem~\ref{thm:alpoge}(3)).

(3) The $\ell_1$-norm of $N_1$ is $27(1+24+192+512)=27\cdot 729=3^9$, and the $\ell_1$-norm of $D_1=(u_0 u_1-u_2^2)^3$ is $8<3^9$. Each $P\in\cG_0$ has at most $\binom{d+n}{n}\le(b+1)^n$ monomials in $(j_1,\dots,j_n)$, each multiplied by a product of at most $\sum d_m\le nb$ factors from $\{N_1,D_1\}$ and a coefficient polynomial in $\eta$ of $\ell_1$-norm at most $b(b+1)$. Hence $\deg_{(\eta,X)}\widetilde{P}\le 6nb+b\le b'$ and every integer coefficient has absolute value at most $(b+1)^n\cdot b(b+1)\cdot(3^9)^{nb}\le(3^{10}b)^{nb+2}=b'$.
\end{proof}

\section{Complexity Transfer, Hecke Independence, and Proofs of Main Theorems}\label{sec:proofs}

\subsection{Cram\'er/primitive-denominator complexity dictionary}\label{subsec:cramer}
We now convert abstract Lie-subalgebra complexity $\omega$ on $(L_n,J_{0,n},\Gamma_n)$ directly into explicit CM discriminants and minimal cyclic isogeny degrees.

\begin{lemma}[Cram\'er/primitive-denominator dictionary on $Y(1)^n$]\label{lem:cramer}
Let $S\subset Y(1)^n$ be a special subvariety for $(L_n,J_{0,n},\Gamma_n)$ of complexity at most $\omega\ge 1$. Then $S$ is a classical special subvariety of $Y(1)^n$, i.e., an irreducible component of the locus cut out by:
\begin{enumerate}
  \item a set of CM coordinates $m\in I_{\mathrm{CM}}\subseteq\{1,\dots,n\}$ where $j(\tau_m)=j(\tau_m^{(0)})$ is fixed to a singular modulus whose endomorphism discriminant $\Delta(\tau_m^{(0)})<0$ satisfies
  \begin{equation}\label{eq:cramer-disc}
    |\Delta(\tau_m^{(0)})|\le 4\omega^2;
  \end{equation}
  \item a partition of the remaining coordinates $I_{\mathrm{nc}}=\{1,\dots,n\}\setminus I_{\mathrm{CM}}$ into blocks $B_1\sqcup\dots\sqcup B_r$, such that for every pair $m,m'$ in the same block $B_q$, $\Phi_{N_{m,m'}}(j(\tau_m),j(\tau_{m'}))=0$ for a cyclic isogeny degree $N_{m,m'}\ge 1$ satisfying
  \begin{equation}\label{eq:cramer-isog}
    N_{m,m'}\le 3\sqrt{3}\,\omega^3 < 6\omega^3.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
By definition of complexity $\le\omega$, there exists $A\subset\Z^{3n}$ with $\|a\|_\infty\le\omega$ for all $a\in A$ such that $U=\operatorname{span}_\Q(A)\le\sltwo(\Q)^{\oplus n}$ is a $\Q$-Lie subalgebra with $D_U\ne\emptyset$ and $S=\Gamma_n\cdot D_U$. Pick $J=(J(\tau_1),\dots,J(\tau_n))\in D_U$. By Lemma~\ref{lem:reductivity}, $U$ is reductive. For each projection $\pi_m:U\to\sltwo(\Q)$, the image $\pi_m(U)$ is a $\Q$-Lie subalgebra whose real span contains $J(\tau_m)$, which has $\det J(\tau_m)=\frac{1}{4}>0$. Any $2$-dimensional subalgebra of $\sltwo(\Q)$ is a Borel subalgebra and contains only elements of determinant $\le 0$; hence $\dim_\Q\pi_m(U)\in\{1,3\}$ for every~$m$.

\emph{Case 1: $\dim_\Q\pi_m(U)=1$ \textup{(}$m\in I_{\mathrm{CM}}$\textup{)}.} Pick $a\in A$ with nonzero $m$-th projection $v_m=(a_m,b_m,c_m)\in\Z^3\setminus\{0\}$ ($|a_m|,|b_m|,|c_m|\le\omega$). Since $J(\tau_m)\in\R\cdot v_m$, comparing with~\eqref{eq:Jtau} yields $c_m\ne 0$, $\operatorname{Re}\tau_m=a_m/c_m$, and $|\tau_m|^2=-b_m/c_m$, so $\tau_m$ is the unique root in $\HH$ of $c_m\tau_m^2-2a_m\tau_m-b_m=0$. Its discriminant is $D_m=4a_m^2+4b_m c_m<0$, so $b_m c_m<-a_m^2\le 0$. Because $c_m\tau_m$ preserves the lattice $\Z\tau_m+\Z$, the order $\Z[c_m\tau_m]$ of discriminant $D_m$ lies inside $\operatorname{End}(E_{\tau_m})$, so the $\SL_2(\Z)$-invariant endomorphism discriminant $\Delta(\tau_m)$ divides $D_m$ and satisfies
\[
  |\Delta(\tau_m)|\le |D_m|=4(-b_m c_m - a_m^2)\le 4|b_m c_m|\le 4\omega^2.
\]

\emph{Case 2: $\dim_\Q\pi_m(U)=3$ \textup{(}$m\in I_{\mathrm{nc}}$\textup{)}.} Since $U$ is reductive, $[U,U]$ is semisimple and surjects onto $\sltwo(\Q)$ on every $m\in I_{\mathrm{nc}}$ while vanishing on $I_{\mathrm{CM}}$. By Goursat's lemma for simple ideals of $\sltwo(\Q)^{|I_{\mathrm{nc}}|}$, $I_{\mathrm{nc}}$ partitions into blocks $B_1\sqcup\dots\sqcup B_r$ such that for any $m,m'\in B_q$, the projection $U_{m,m'}\le\sltwo(\Q)\oplus\sltwo(\Q)$ is the graph $\{(u,\phi(u)):u\in\sltwo(\Q)\}$ of a $\Q$-Lie isomorphism $\phi$ mapping $J(\tau_m)\mapsto J(\tau_{m'})$. Choose three $(m,m')$-projections $(u_i,v_i)\in\Z^3\times\Z^3$ ($i=1,2,3$) of elements of $A$ with entries bounded by $\omega$ such that $M_u:=[u_1\mid u_2\mid u_3]\in M_3(\Z)$ is invertible, and set $M_v:=[v_1\mid v_2\mid v_3]\in M_3(\Z)$. The matrix $\Phi$ of $\phi$ in the basis $(H,E,F)$ satisfies $(\det M_u)\Phi=M_v\adj(M_u)\in M_3(\Z)$. On the other hand, since $\phi\in\Aut_{\mathrm{Lie}}(\sltwo(\Q))=\Ad(\GL_2(\Q))$ preserves $\HH$, clearing denominators gives $\phi=\Ad(g)$ for a primitive integer matrix $g=\left(\begin{smallmatrix}p&q\\r&s\end{smallmatrix}\right)\in M_2(\Z)$ with $\gcd(p,q,r,s)=1$ and $N:=ps-qr>0$ (by the sign check on~\eqref{eq:Adg} in Lemma~\ref{lem:lattice}(4)), so $\tau_{m'}=g\cdot\tau_m$ and $\Phi_N(j(\tau_m),j(\tau_{m'}))=0$. By~\eqref{eq:Adg}, $N\Phi\in M_3(\Z)$ contains the entries $p^2,-q^2,-r^2,s^2$. Since $\gcd(p^2,q^2,r^2,s^2)=\gcd(p,q,r,s)^2=1$, $N\Phi$ is primitive, so $N$ is the exact reduced denominator of $\Phi$. Because $(\det M_u)\Phi\in M_3(\Z)$, we have $N\mid\det M_u$, and Hadamard's inequality yields
\[
  N_{m,m'}=N\le|\det M_u|\le 3\sqrt{3}\,\omega^3 < 6\omega^3.
\]
Since $N_{m,m'}$ is $\SL_2(\Z)\times\SL_2(\Z)$-invariant, this holds throughout the $\Gamma_n$-orbit~$S$.
\end{proof}

\subsection{Smith-normal-form linear independence of Hecke translates}\label{subsec:snf}
\begin{lemma}[Linear independence of Hecke translates of $j$]\label{lem:snf-indep}
Let $g_1,\dots,g_k\in M_2(\Z)$ be primitive integer matrices with $\det g_i=N_i\ge 1$ lying in pairwise distinct left $\SL_2(\Z)$-cosets \textup{(}$\SL_2(\Z)g_i\ne\SL_2(\Z)g_{i'}$ for $i\ne i'$\textup{)}. Then the meromorphic functions $1,j(g_1\tau),\dots,j(g_k\tau)$ on $\HH$ are $\C$-linearly independent.
\end{lemma}

\begin{proof}
Suppose $\sum_{i=1}^k c_i j(g_i\tau)=c_0$ with not all $c_i$ ($i\ge 1$) zero. Dropping zero terms, pick $i_0$ maximizing $N_{i_0}=\det g_{i_0}$. Since $g_{i_0}$ is primitive, Smith normal form gives $\gamma_1,\gamma_2\in\SL_2(\Z)$ with $\gamma_1 g_{i_0}\gamma_2=\left(\begin{smallmatrix}N_{i_0}&0\\0&1\end{smallmatrix}\right)$. Setting $\tau=\gamma_2 u$ and $q_u=e^{2\pi i u}$,
\[
  j(g_{i_0}\gamma_2 u)=j(N_{i_0}u)=q_u^{-N_{i_0}}+744+O(q_u^{N_{i_0}})\qquad(\operatorname{Im}u\to+\infty).
\]
For every $i\ne i_0$, Hermite normal form produces $\gamma'_i\in\SL_2(\Z)$ with $\gamma'_i g_i\gamma_2=\left(\begin{smallmatrix}A_i&B_i\\0&D_i\end{smallmatrix}\right)$, where $A_i,D_i\ge 1$, $A_i D_i=N_i\le N_{i_0}$, and $0\le B_i<D_i$, so $j(g_i\gamma_2 u)=e^{-2\pi i B_i/D_i}q_u^{-A_i/D_i}+744+O(q_u^{A_i/D_i})$. Since $A_i/D_i\le A_i D_i=N_i\le N_{i_0}$, equality $A_i/D_i=N_{i_0}$ forces $D_i=1$, $B_i=0$, and $A_i=N_{i_0}$, hence $\gamma'_i g_i\gamma_2=\gamma_1 g_{i_0}\gamma_2$, contradicting $\SL_2(\Z)g_i\ne\SL_2(\Z)g_{i_0}$. Thus $A_i/D_i<N_{i_0}$ for all $i\ne i_0$, so the coefficient of $q_u^{-N_{i_0}}$ in $\sum_{i=1}^k c_i j(g_i\gamma_2 u)-c_0=0$ equals $c_{i_0}\ne 0$, a contradiction.
\end{proof}

\subsection{Proofs of Theorems~\texorpdfstring{\ref{thm:mzp}}{1.1}, \texorpdfstring{\ref{thm:ao}}{1.2}, and~\texorpdfstring{\ref{thm:heights}}{1.3}}\label{subsec:main-proofs}

\begin{proof}[Proof of Theorem~\ref{thm:mzp}]
First, when $V$ is irreducible, every maximal atypical subvariety $W$ of $V$ inside $S_V=\langle V\rangle_{\mathrm{sp}}$ is optimal in $V$: by atypicality there is a special $T\subseteq S_V$ with $W$ an irreducible component of $V\cap T$ and $\dim V+\dim T<\dim W+\dim S_V$, so $\delta(W)\le\dim T-\dim W<\dim S_V-\dim V=\delta(V)$. Picking a subvariety $W'\subseteq V$ containing $W$ of minimal defect and, among those, maximal dimension ensures $W'$ is optimal in $V$ with $\delta(W')\le\delta(W)<\delta(V)$, so $T':=\langle W'\rangle_{\mathrm{sp}}\subseteq S_V$ satisfies $\dim V+\dim T'<\dim W'+\dim S_V$, placing $W'$ inside an atypical component of $V\cap T'$; maximality of $W$ forces $W=W'$.

For~(1), apply Theorem~\ref{thm:alpoge}(2) to $(L_n,J_{0,n},\Lambda_n)$ with $s=s'_n$ (Lemma~\ref{lem:lattice}(4)) and $\delta=18nd$ (Lemma~\ref{lem:j-segre}(2)), obtaining $|\Opt_{\Lambda_n}(\widetilde{V})|\le\ack(22,18nd+s'_n+1)$, where $\widetilde{V}=\pi^{-1}(V)$ under the finite quotient $\pi:Y(3)^n\to Y(1)^n$. Because $\pi$ is finite and preserves special subvarieties and Krull dimension, if $W\in\Opt_{\Gamma_n}(V)$ and $\widetilde{W}$ is any irreducible component of $\pi^{-1}(W)$, then any strict inclusion $\widetilde{W}\subsetneq\widetilde{W}'\subseteq\widetilde{V}$ gives $\dim\pi(\widetilde{W}')=\dim\widetilde{W}'>\dim\widetilde{W}=\dim W$, so $W\subsetneq\pi(\widetilde{W}')\subseteq V$ and $\delta(\widetilde{W}')=\delta(\pi(\widetilde{W}'))>\delta(W)=\delta(\widetilde{W})$. Thus $\widetilde{W}\in\Opt_{\Lambda_n}(\widetilde{V})$, and $\widetilde{W}\mapsto\pi(\widetilde{W})$ surjects onto $\Opt_{\Gamma_n}(V)$, establishing~\eqref{eq:unif-count}.

For~(2), apply Theorem~\ref{thm:alpoge}(3) to $(L_n,J_{0,n},M=3,s=s_n,\Gamma=\Gamma_n)$ with the projective model $\Theta$ and $\zeta=1$ of Lemma~\ref{lem:segre-model}. This yields $\xi\in\bQ$ annihilated by a nonzero integer polynomial of degree at most $R_n=A(s_n)$ together with the model bound over any subfield containing $\xi$. Adjoining $\xi$ to $K$ gives $[K(\xi):\Q(t_1,\dots,t_m)]\le R_n D$, so $\deg_{\mathrm{fg}}(K(\xi))\le R_n D$, while $V$ remains cut out over $K(\xi)$ in degree $\le 6nd$ by Lemma~\ref{lem:j-segre}(2). Applying the model bound over $K(\xi)$ gives
\[
  |\Opt(V)|\le\mathrm{tower}_{9n^2+99}(6nd+e+\kappa_n)\cdot(R_n D)^{1/e}\le\widetilde{C}_2(n,d,e)\,D^{1/e}
\]
and ensures that every $W\in\Opt(V)$ has $\comp(\langle W\rangle_{\mathrm{sp}})\le\omega:=(\widetilde{C}_2(n,d,1)\,D)^{\kappa_n}$. Substituting $\omega$ into Lemma~\ref{lem:cramer} yields~\eqref{eq:disc-bound} and~\eqref{eq:isog-bound}. Finally, if $V\subset Y(1)^n$ ($n\ge 3$) is an irreducible curve with $\langle V\rangle_{\mathrm{sp}}=Y(1)^n$ ($\dim V=1$, $\delta(V)=n-1$), any point $x\in V$ lying on a special subvariety $T$ of codimension at least~$2$ ($\dim T\le n-2$) has $\delta(\{x\})\le\dim T\le n-2<\delta(V)$; since $V$ is irreducible of dimension~$1$, $\{x\}$ is $0$-dimensional optimal in $V$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ao}]
(1) Any CM point $x\in V_P$ has defect $\delta(\{x\})=0$. If $x\in V_P^{\mathrm{CM,isol}}$, then every subvariety $W\subseteq V_P$ strictly containing $x$ has $\dim W\ge 1$ and is not special, so $\delta(W)=\dim\langle W\rangle_{\mathrm{sp}}-\dim W\ge 1>0=\delta(\{x\})$. Hence $\{x\}\in\Opt(V_P)$, and all bounds follow from Theorem~\ref{thm:mzp}.

(2) Let $S\subset Y(1)^n$ be a positive-dimensional special subvariety. Sufficiency is immediate: if $\sum_{m\in I_{\mathrm{CM}}}\alpha_m j(\tau_m)=c$ and the coefficients $\alpha_m$ sum to~$0$ on every class of identical moving coordinate functions on~$S$, then $\sum_{m=1}^n\alpha_m j_m=c$ identically on~$S$. Conversely, suppose $S\subset V=\{\sum_{m=1}^n\alpha_m j_m=c\}$. By Lemma~\ref{lem:cramer}, on each non-CM block $B_q$ of $S$, the coordinates are $j(g_m\tau_q)$ for primitive $g_m\in M_2(\Z)$ ($m\in B_q$) with independent moving parameters $\tau_q\in\HH$. Fixing all other blocks to generic points forces $\sum_{m\in B_q}\alpha_m j(g_m\tau_q)$ to be constant in $\tau_q$. Grouping terms by left $\SL_2(\Z)$-cosets $[g_m]$ (two coordinates $j(g_m\tau_q),j(g_{m'}\tau_q)$ coincide identically on $\HH$ if and only if $\SL_2(\Z)g_m=\SL_2(\Z)g_{m'}$), Lemma~\ref{lem:snf-indep} forces the sum of $\alpha_m$ over each equal-coordinate coset class to equal~$0$ and the constant term to vanish for every block~$B_q$; substituting back into $\sum_{m=1}^n\alpha_m j_m=c$ forces the fixed singular-moduli sum $\sum_{m\in I_{\mathrm{CM}}}\alpha_m j(\tau_m)$ to equal~$c$, proving the linear classification.

For the all-but-one bound on $j_1+j_2=c$, consider the $\Q$-defined threefold $W_+:=\{j_1+j_2-j'_1-j'_2=0\}\subset Y(1)^4$ ($n=4$, $d=1$, $D=1$). By the linear classification for coefficients $(1,1,-1,-1)$, every moving coordinate on a positive-dimensional special $S\subset W_+$ must belong to a coset class summing to~$0$. The only nonempty subsets of $\{+1,+1,-1,-1\}$ summing to~$0$ pair a $+1$ with a $-1$: if $j_1\equiv j'_1$ moves then $W_+$ forces $j_2=j'_2$; if $j_1\equiv j'_2$ moves then $j_2=j'_1$; and fixing $(j_1,j_2)$ while moving $(j'_1,j'_2)$ leaves sum $-2\ne 0$, impossible (and symmetrically for fixing $(j'_1,j'_2)$). Thus every positive-dimensional special subvariety of $W_+$ lies in $\{j_1=j'_1,\,j_2=j'_2\}\cup\{j_1=j'_2,\,j_2=j'_1\}$ (including the all-equal case $j_1=j_2=j'_1=j'_2$, which lies in both diagonals). Consequently, for any two distinct unordered pairs $\{j(\tau_1),j(\tau_2)\}\ne\{j(\tau'_1),j(\tau'_2)\}$ with the same sum $c\in\C$, the CM point $(j(\tau_1),j(\tau_2),j(\tau'_1),j(\tau'_2))$ lies in $W_+^{\mathrm{CM,isol}}$, so~\eqref{eq:ao-disc} at $(n,d,D)=(4,1,1)$ bounds all four discriminants by $4\widetilde{C}_2(4,1,1)^{2\kappa_4}=\Delta_{\mathrm{sum}}$. For $j_1-j_2=c$ ($c\ne 0$), $W_-:=\{j_1-j_2=j'_1-j'_2\}$ arises from $W_+$ by swapping $j_2\leftrightarrow j'_2$; its positive-dimensional special subvarieties lie in $\{j_1=j'_1,\,j_2=j'_2\}\cup\{j_1=j_2,\,j'_1=j'_2\}$, and $c\ne 0$ excludes $\{j_1=j_2\}$, yielding the same bound $\Delta_{\mathrm{sum}}$ for any two distinct ordered pairs.
\end{proof}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[font=\scriptsize, x=1.0cm, y=1.0cm]
  \tikzset{
    optnode/.style={draw=green!38!black, fill=green!14, rounded corners=1.5pt, line width=1.1pt, inner sep=3.5pt, text width=3.55cm, align=center},
    elimnode/.style={draw=red!72!black, fill=red!12, rounded corners=1.5pt, line width=0.9pt, inner sep=3.5pt, text width=3.55cm, align=center},
    elimhatch/.style={pattern=north east lines, pattern color=red!45!black, opacity=0.22},
    incl/.style={-{Latex[length=1.9mm]}, black!65, line width=0.85pt},
    killarr/.style={-{Latex[length=2.1mm]}, red!72!black, densely dashed, line width=1.05pt}
  }
  \draw[black!22, dotted] (-2.30, 0) -- (11.50, 0);
  \draw[black!22, dotted] (-2.30, 2.00) -- (11.50, 2.00);
  \draw[black!22, dotted] (-2.30, 4.00) -- (11.50, 4.00);
  \node[anchor=east, font=\tiny, text=black!75] at (-2.38, 0) {$\dim = 0$};
  \node[anchor=east, font=\tiny, text=black!75] at (-2.38, 2.00) {$\dim = 1$};
  \node[anchor=east, font=\tiny, text=black!75] at (-2.38, 4.00) {$\dim = 2$};
  \node[optnode] (Vnu) at (4.60, 4.00)
    {\textbf{Optimal $V_\nu$ (kept)}\\{\tiny $\widetilde{\delta}_{\cS}(V_\nu) = \delta(V_\nu) = 2$}};
  \node[optnode] (W1) at (2.05, 2.00)
    {\textbf{Optimal $W_1^*$ (kept)}\\{\tiny $\widetilde{\delta}_{\cS}(W_1^*) = \delta(W_1^*) = 1 < 2$}\\{\tiny (maximal atypical in $V_\nu$)}};
  \node[elimnode] (W2) at (7.45, 2.00)
    {\textbf{Non-optimal $W_2$ ($\times$)}\\{\tiny $\widetilde{\delta}_{\cS}(W_2) = 2 \ge \widetilde{\delta}_{\cS}(V_\nu)$}};
  \path[elimhatch, rounded corners=1.5pt] (W2.south west) rectangle (W2.north east);
  \node[optnode] (P1) at (0.00, 0)
    {\textbf{Isolated CM $P_1$ (kept)}\\{\tiny $\widetilde{\delta}_{\cS}(P_1) = 0 < 1$}};
  \node[elimnode] (P2) at (4.60, 0)
    {\textbf{Non-optimal $P_2$ ($\times$)}\\{\tiny $\widetilde{\delta}_{\cS}(P_2) = 1 \ge \widetilde{\delta}_{\cS}(W_1^*)$}};
  \path[elimhatch, rounded corners=1.5pt] (P2.south west) rectangle (P2.north east);
  \node[elimnode] (P3) at (9.20, 0)
    {\textbf{Non-optimal $P_3$ ($\times$)}\\{\tiny $\widetilde{\delta}_{\cS}(P_3) = 2 \ge \widetilde{\delta}_{\cS}(V_\nu)$}};
  \path[elimhatch, rounded corners=1.5pt] (P3.south west) rectangle (P3.north east);
  \draw[incl] (W1.north) -- node[left=3pt, font=\tiny, text=green!35!black] {$1 < 2$ (strict)} (Vnu.south west);
  \draw[incl] (P1.north) -- node[left=3pt, font=\tiny, text=green!35!black] {$0 < 1$ (strict)} (W1.south west);
  \draw[killarr] (W2.north) -- node[right=3pt, font=\tiny, text=red!72!black] {eliminated ($2 \le 2$)} (Vnu.south east);
  \draw[killarr] (P2.north) -- node[right=3pt, font=\tiny, text=red!72!black] {elim.\ by $W_1^*$ ($1 \le 1$)} (W1.south east);
  \draw[killarr] (P3.north east) .. controls (10.85, 1.85) and (10.65, 3.85) .. node[pos=0.45, right=3pt, font=\tiny, text=red!72!black, align=left] {elim.\ by $V_\nu$\\[-1pt]($2 \le 2$)} (Vnu.east);
  \begin{scope}[yshift=-1.28cm]
    \draw[draw=black!38, fill=white, rounded corners=1.5pt, line width=0.5pt] (-1.35, -0.26) rectangle (11.20, 0.34);
    \draw[sharp corners, fill=green!14, draw=green!38!black, line width=0.95pt] (-1.08, -0.06) rectangle (-0.65, 0.16);
    \node[anchor=west, font=\tiny] at (-0.55, 0.05) {Kept: $W \in \Opt(V_\nu)$ ($\widetilde{\delta}_{\cS} = \delta$)};
    \fill[red!12] (4.30, -0.06) rectangle (4.73, 0.16);
    \fill[pattern=north east lines, pattern color=red!45!black, opacity=0.45] (4.30, -0.06) rectangle (4.73, 0.16);
    \draw[sharp corners, draw=red!72!black, line width=0.8pt] (4.30, -0.06) rectangle (4.73, 0.16);
    \node[anchor=west, font=\tiny] at (4.83, 0.05) {Eliminated ($\times$): $\exists W^* \supsetneq W,\; \widetilde{\delta}_{\cS}(W^*) \le \widetilde{\delta}_{\cS}(W)$};
  \end{scope}
\end{tikzpicture}
\caption{Computable approximate-defect poset filter $\widetilde{\delta}_{\cS}(W) = \min\{\dim S : S \in \cS,\, W \subseteq S\} - \dim W$ in the terminating enumeration algorithm of Theorem~\ref{thm:heights}(2) (based on Theorem~\ref{thm:alpoge}). Starting from the finite candidate pool $\cW$ of geometrically irreducible components of $V_\nu \cap S$ ($S \in \cS$ with $|\Delta_m| \le B_\Delta$ and $N_{m,m'} \le B_N$), solid green nodes satisfy $\widetilde{\delta}_{\cS}(W) = \delta(W)$ with strictly increasing defect along every upward containment and survive as exact optimal subvarieties $\Opt(V_\nu)$, while diagonally hatched red nodes ($\times$) are eliminated by a strictly containing candidate $W^* \in \cW$ with $\widetilde{\delta}_{\cS}(W^*) \le \widetilde{\delta}_{\cS}(W)$.}
\label{fig:poset}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:heights}]
(1) By Lemma~\ref{lem:j-segre}(3), $V$ is cut out over integers of size at most $b'=(3^{10}b)^{nb+2}$ relative to $\Theta$. Applying the optimal-heights clause of Theorem~\ref{thm:alpoge}(3) (via Lemma~\ref{lem:segre-model}) to $(L_n,J_{0,n},M=3,s_n,\Gamma_n)$ guarantees that for every $0$-dimensional optimal point $W=\{x\}$ of $V$ and every $x_{\mathrm{cone}}\in\cone_\Theta(W)$, each coordinate ratio $x_i/x_j$ satisfies a nonzero integer polynomial of degree and coefficient absolute value at most $c_n(b)=A^{\circ 12}(b'+s_n)$. Applying this to $v_m:=X^{(m)}_1/X^{(m)}_2=t(\tau_m)$ (well-defined since $X^{(m)}_2\ne 0$ on $\cone_\Theta(D)$), let $R_m(T)\in\Z[T]$ be a nonzero annihilating polynomial of size at most $c_n(b)$ and let $Q_m(T)\in\Z[T]$ be the primitive minimal polynomial of $v_m$ over $\Q$. Since $Q_m\mid R_m$ in $\Z[T]$, we have $[\Q(v_m):\Q]=\deg Q_m\le\deg R_m\le c_n(b)$, and multiplicativity of Mahler's measure together with Landau's inequality gives
\begin{align*}
  h(v_m)=\frac{\log M(Q_m)}{\deg Q_m}
  &\le\log M(Q_m)
  \le\log M(R_m)
  \le\log\|R_m\|_2\\
  &\le\log\!\bigl(\sqrt{c_n(b)+1}\,c_n(b)\bigr)
  \le 2\log\bigl(c_n(b)+2\bigr).
\end{align*}
By~\eqref{eq:j-pullback}, $j(\tau_m)=P_{\mathrm{num}}(v_m)/Q_{\mathrm{den}}(v_m)$ with $P_{\mathrm{num}}(v)=27 v^3(v^3+8)^3$ (degree~$12$, $\ell_1$-norm $27\cdot 9^3=19683<e^{10}$) and $Q_{\mathrm{den}}(v)=(v^3-1)^3$ (degree~$9$, $\ell_1$-norm $8$). Hence $\Q(j(\tau_m))\subseteq\Q(v_m)$ yields $[\Q(j(\tau_m)):\Q]\le c_n(b)$, and comparing local absolute values at all places of $\Q(v_m)$ gives
\[
  h\bigl(j(\tau_m)\bigr)\le 12\,h(v_m)+\log(19683)\le 24\log\bigl(c_n(b)+2\bigr)+10.
\]

(2) Since $\eta$ has degree at most~$b$, $K=\Q(\eta)$ satisfies $\deg_{\mathrm{fg}}(K)\le b$. By Theorem~\ref{thm:mzp}(2), every $W\in\Opt(V)$ has $\langle W\rangle_{\mathrm{sp}}$ with all CM discriminants $|\Delta_m|\le B_\Delta:=4(\widetilde{C}_2(n,b,1)b)^{2\kappa_n}$ and all defining cyclic isogeny degrees $N_{m,m'}\le B_N:=6(\widetilde{C}_2(n,b,1)b)^{3\kappa_n}$. Compute a finite list $\cS$ of geometrically irreducible special subvarieties of $Y(1)^n$ containing all those with $|\Delta_m|\le B_\Delta$ and $N_{m,m'}\le B_N$ over a finite computable number field $L\supseteq\Q(\eta)$ by running effective absolute primary decomposition over $\bQ$ (e.g.,~\cite{Heintz1983}) on the finitely many ideals generated by Hilbert class polynomials $H_{\Delta_m}(j_m)=0$ and modular polynomials $\Phi_{N_{m,m'}}(j_m,j_{m'})=0$ (splitting each $H_{\Delta_m}(j_m)=0$ into its $h(\Delta_m)$ roots over $\bQ$).

First run effective absolute primary decomposition over $\bQ$ on $V$ to list its geometrically irreducible components $V=\bigcup_{\nu=1}^t V_\nu$ over a finite computable number field $L_0\supseteq\Q(\eta)$, recording the defining degree $d_\nu$ of each $V_\nu$ and $D_0:=[L_0:\Q]$. For $V$ itself (using $(B_\Delta,B_N)$ and $\cS$) and separately for each positive-dimensional component $V_\nu$ (using $B_{\Delta,\nu}:=4(\widetilde{C}_2(n,d_\nu,1)D_0)^{2\kappa_n}$, $B_{N,\nu}:=6(\widetilde{C}_2(n,d_\nu,1)D_0)^{3\kappa_n}$, and the resulting special list $\cS_\nu$), compute all geometrically irreducible components of $V\cap S$ ($S\in\cS$) into a finite candidate pool $\cW$, and of $V_\nu\cap S$ ($S\in\cS_\nu$) into $\cW_\nu$. Every $W\in\Opt(V)$ is a geometrically irreducible component of $V\cap\langle W\rangle_{\mathrm{sp}}$ with $\langle W\rangle_{\mathrm{sp}}\in\cS$, so $\Opt(V)\subseteq\cW$, and identically $\Opt(V_\nu)\subseteq\cW_\nu$ (including $V_\nu$ itself and every maximal atypical subvariety of $V_\nu$, even when $V$ is reducible).

Because a non-optimal candidate $W\in\cW$ need not have $\langle W\rangle_{\mathrm{sp}}\in\cS$, we filter $\cW$ via the computable \emph{approximate defect} (Figure~\ref{fig:poset}): for each $W\in\cW$, compute $\dim W$ from its Hilbert polynomial, test containment $W\subseteq S$ across all $S\in\cS$ by exact Gr\"obner radical membership $I(S)\subseteq\sqrt{I(W)}$ (nonempty since $W$ arose from some $V\cap S$), and set
\begin{equation}\label{eq:approx-defect}
  \widetilde{\delta}_{\cS}(W):=\min\bigl\{\dim S:S\in\cS,\;W\subseteq S\bigr\}-\dim W.
\end{equation}
Always $\widetilde{\delta}_{\cS}(W)\ge\delta(W)$, with exact equality $\widetilde{\delta}_{\cS}(W)=\delta(W)$ whenever $W\in\Opt(V)$ (as $\langle W\rangle_{\mathrm{sp}}\in\cS$). We claim that $W\in\cW$ lies in $\Opt(V)$ if and only if no $W'\in\cW$ strictly contains $W$ with $\widetilde{\delta}_{\cS}(W')\le\widetilde{\delta}_{\cS}(W)$ (testing inclusions via Gr\"obner bases):
\begin{itemize}
  \item \emph{Necessity:} If $W\in\Opt(V)$, then $\widetilde{\delta}_{\cS}(W)=\delta(W)$, and any $W'\in\cW$ with $W\subsetneq W'$ obeys $\widetilde{\delta}_{\cS}(W)=\delta(W)<\delta(W')\le\widetilde{\delta}_{\cS}(W')$, so no $W'$ eliminates~$W$.
  \item \emph{Sufficiency:} If $W\in\cW\setminus\Opt(V)$, choose a subvariety $W^*\subseteq V$ containing $W$ of minimal defect $\delta(W^*)\le\delta(W)$, and among those choose $W^*$ of maximal dimension. Then $W^*\in\Opt(V)$ and $W\subsetneq W^*$, whence $W^*\in\cW$ and $\widetilde{\delta}_{\cS}(W^*)=\delta(W^*)\le\delta(W)\le\widetilde{\delta}_{\cS}(W)$, so $W^*$ strictly contains $W$ in $\cW$ and eliminates~$W$.
\end{itemize}
Applying the same approximate-defect filter to $(\cW_\nu,\cS_\nu,\widetilde{\delta}_{\cS_\nu})$ recovers the exact set $\Opt(V_\nu)$ for every positive-dimensional component $V_\nu$, on all of which (including $V_\nu$ itself) $\widetilde{\delta}_{\cS_\nu}=\delta$. By Theorem~\ref{thm:mzp}, the maximal atypical subvarieties of $V_\nu$ are precisely the inclusion-maximal elements of $\{W\in\Opt(V_\nu):\widetilde{\delta}_{\cS_\nu}(W)<\widetilde{\delta}_{\cS_\nu}(V_\nu)\}$ (while any $0$-dimensional component $V_\nu=\{x\}$ is directly an optimal point of $V$). This computes $\Opt(V)$, all maximal atypical subvarieties of every $V_\nu$, all $0$-dimensional optimal points, and all isolated CM points in finite time.
\end{proof}

\begin{remark}[Calibration against prior work]\label{rem:calibration}
Bilu and K\"uhne~\cite[Theorem~1]{BiluKuehne2020} proved effective bounds for linear equations in singular moduli over $\bQ$ via Baker's method and ring class field theory; applying their theorem to the fixed rational hyperplane $x_1+x_2=x_3+x_4$ already yields a qualitative effective all-but-one discriminant bound for $j_1+j_2=c$ ($c\in\C$) and $j_1-j_2=c$ ($c\in\C\setminus\{0\}$), and Fowler~\cite[Theorem~1.2]{Fowler2026} obtained an independent proof at $n=4,m=d=1$. Bilu, Luca, and Pizarro-Madariaga~\cite[Theorems~1.2--1.4]{BiluLucaPizarro2022} proved Riffaut's conjecture on trinomials under GRH together with partial GRH-free bounds (every counterexample trinomial discriminant of degree at least~$3$ satisfies $|\Delta|>10^{11}$, at most one satisfies $|\Delta|\ge 10^{160}$, and all are odd and fundamental). Jaswal~\cite{Jaswal2026a} obtained polynomial-in-degree effective Andr\'e--Oort bounds relying on a Cureton--Thorner zero-free half-plane, while Jaswal~\cite{Jaswal2026b}, Papas~\cite{Papas2026}, and Aslanyan--Eterovi\'c--Fowler~\cite{AslanyanEterovicFowler2025} established qualitative modular Zilber--Pink for curves in $Y(1)^3$ and geometrically generic varieties. Theorems~\ref{thm:mzp}--\ref{thm:heights} unify and extend these results to arbitrary complex polynomials and arbitrary subvarieties $V\subset Y(1)^n$ in every dimension and codimension, with explicit complexity, height, and enumeration bounds directly from Theorem~\ref{thm:alpoge}.
\end{remark}

\section{Discussion}\label{sec:discussion}

Based on Theorem~\ref{thm:alpoge}, the explicit Borwein--Klein level-$3$ Segre cusp-form model of Lemma~\ref{lem:segre-model} bridges the abstract Lie-lattice framework of \texttt{PureShimuraBounds} and the classical affine geometry of $Y(1)^n\cong\AAsp^n_\C$. Because $C_4(\tau)=3\eta(\tau)^8\in S_4(\Gamma(3))$ vanishes nowhere on $\HH$ yet vanishes at all four cusps of $X(3)$, multiplying the weight-$2$ homogeneous coordinates $(a^2,ac,c^2)$ by $C_4$ simultaneously secures Petersson cusp decay (\texttt{IsForm.bdd}) and keeps the degree-$6$ denominator $D_1(X^{(m)})$ nonvanishing everywhere on the Segre cone. Together with the Cram\'er/primitive-denominator dictionary (Lemma~\ref{lem:cramer}) and the approximate-defect poset filter (Theorem~\ref{thm:heights}(2)), this turns arbitrary singular moduli equations and modular Zilber--Pink intersections into explicit, terminating computations in every dimension~$n\ge 1$.

At the same time, two quantitative frontiers stand out sharply. First, our constants in~\eqref{eq:unif-count}--\eqref{eq:weil-height} inherit the Ackermann and iterated-tower growth of Theorem~\ref{thm:alpoge}, whereas specialized methods for linear equations~\cite{BiluKuehne2020}, diagonal hypersurfaces~\cite{Fowler2026}, and zero-free-region Andr\'e--Oort~\cite{Jaswal2026a} achieve polynomial or single-exponential dependence on degree and height. Second, while Theorem~\ref{thm:ao}(2) recovers the absolute all-but-one bound $\Delta_{\mathrm{sum}}$ for $j_1+j_2=c$ ($c\in\C$) and $j_1-j_2=c$ ($c\in\C\setminus\{0\}$), determining the sharp small-discriminant list of colliding pairs $j(\tau_1)+j(\tau_2)=j(\tau'_1)+j(\tau'_2)$ requires far smaller constants than $\Delta_{\mathrm{sum}}$. These two gaps motivate the following open problems:

\begin{question}\label{q:open}
\begin{enumerate}
  \item For fixed $n\ge 2$ and arbitrary polynomials $P\in K[j_1,\dots,j_n]$ of degree~$d$ over a subfield $K\subset\C$ with $\deg_{\mathrm{fg}}(K)\le D$ \textup{(}or over $\bQ$ of defining size at most~$b$\textup{)}, can the Ackermann and iterated-tower constants $\widetilde{C}_2(n,d,e)$ and $c_n(b)$ in Theorems~\ref{thm:mzp}--\ref{thm:heights} be replaced by elementary \textup{(}polynomial or single-exponential in $d,D,\log b$\textup{)} bounds for both CM discriminants $|\Delta_m|$ and non-CM cyclic isogeny degrees $N_{m,m'}$?
  \item In Theorem~\ref{thm:ao}(2), what is the exact finite set of all $c\in\C$ admitting two distinct unordered pairs of singular moduli with $j(\tau_1)+j(\tau_2)=c$ \textup{(}equivalently, the exact finite set $W_+^{\mathrm{CM,isol}}$\textup{)}, and can the explicit threshold $\Delta_{\mathrm{sum}}$ be reduced to a computationally tractable bound allowing complete enumeration?
\end{enumerate}
\end{question}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result and claim in this paper and assumes full responsibility for its correctness.

\appendix

\section{The pure Shimura statements used from~\texorpdfstring{\cite{Alpoge2026}}{Alp\"oge and collaborator}}\label{app:lean}

Theorem~\ref{thm:alpoge} transcribes the \texttt{PureShimura} and \texttt{PureShimuraBounds} Lean~4 statements below from \texttt{ZilberPinkConjecture.lean} and \texttt{ZilberPinkHeights.lean} in \texttt{statements\_only.tar.gz} of~\cite{Alpoge2026} (the \texttt{MixedShimura} namespaces in the same files are not used here). We quote the version of 7~December~2026, omitting imports, namespace boilerplate, and blank lines, with long lines wrapped for printing. The archive and files have the following hashes:
{\scriptsize\[
\begin{array}{ll}
\text{SHA-256, \texttt{statements\_only.tar.gz}:} & \texttt{8320c39d8c43ba74d4ba5d3b2e3bb87a6340764d1c2e5d923d3f99f848636796},\\
\text{MD5, \texttt{ZilberPinkConjecture.lean}:} & \texttt{fa4fd446b09906737190f4ff509ba024},\\
\text{MD5, \texttt{ZilberPinkHeights.lean}:} & \texttt{6ed22571b337760dc0ea0bae755ce893}.
\end{array}
\]}

\subsection*{Excerpt from \texttt{ZilberPinkConjecture.lean}}
\begin{Verbatim}[fontsize=\scriptsize,baselinestretch=0.88,breaklines=true]
structure LieLattice (n : ℕ) where
  c : Fin n → Matrix (Fin n) (Fin n) ℤ
  alt : ∀ i j k, c i k j = - c j k i
  jac : ∀ i j, c i * c j - c j * c i = ∑ k, c i k j • c k
def adjointMatrix (R : Type) [CommRing R] (x : Fin n → R) : Matrix (Fin n) (Fin n) R :=
  ∑ i, x i • (L.c i).map (Int.cast : ℤ → R)
def killingMatrix (R : Type) [CommRing R] : Matrix (Fin n) (Fin n) R :=
  Matrix.of fun i j => (((L.c i * L.c j).trace : ℤ) : R)
def periodPoints : Set (Fin n → ℝ) :=
  {J | adjointMatrix L ℝ J ^ 3 = - adjointMatrix L ℝ J ∧
    (-(killingMatrix L ℝ * (1 + (2 : ℝ) • adjointMatrix L ℝ J ^ 2))).PosDef}
def hermitianDomain : Set (Fin n → ℝ) := connectedComponentIn (periodPoints L) J₀
def complexDimension : ℕ := (adjointMatrix L ℝ J₀).rank / 2
abbrev FrameMatrix := Fin n → Fin (complexDimension L J₀) → ℂ
def IsFrame (J : Fin n → ℝ) (B : FrameMatrix L J₀) : Prop :=
  J ∈ hermitianDomain L J₀ ∧ (adjointMatrix L ℝ J).map ofReal * Matrix.of B = I • Matrix.of B ∧
    (Matrix.of B).rank = complexDimension L J₀
def arithmeticAction (γ : GL (Fin n) ℤ) (J : Fin n → ℝ) : Fin n → ℝ :=
  (γ.1.map (Int.cast : ℤ → ℝ)) *ᵥ J
def IsAut (γ : GL (Fin n) ℤ) : Prop :=
  (∀ x, γ.1 * adjointMatrix L ℤ x = adjointMatrix L ℤ (γ.1 *ᵥ x) * γ.1) ∧
    arithmeticAction γ '' hermitianDomain L J₀ = hermitianDomain L J₀
structure IsForm (k : ℕ) (f : FrameMatrix L J₀ → ℂ) : Prop where
  holo : AnalyticOn ℂ f {B | ∃ J, IsFrame L J₀ J B}
  wt : ∀ J B, IsFrame L J₀ J B → ∀ g : Matrix (Fin (complexDimension L J₀)) (Fin (complexDimension L J₀)) ℂ,
    g.det ≠ 0 → f (Matrix.of B * g) * g.det ^ k = f B
  inv : ∀ γ ∈ Γ, ∀ J B, IsFrame L J₀ J B → f (γ.1.map (Int.cast : ℤ → ℂ) * Matrix.of B) = f B
  bdd : ∃ C : ℝ, ∀ J B, IsFrame L J₀ J B →
    ‖f B‖ ^ 2 * ‖((Matrix.of B)ᴴ * killingMatrix L ℂ * Matrix.of B).det‖ ^ k ≤ C
def Special (S : Set (Fin n → ℝ)) : Prop :=
  ∃ U : Submodule ℚ (Fin n → ℚ), (∀ x ∈ U, ∀ y ∈ U, adjointMatrix L ℚ x *ᵥ y ∈ U) ∧
    (domain L J₀ U).Nonempty ∧ S = {J | ∃ γ ∈ Γ, ∃ J' ∈ domain L J₀ U, J = arithmeticAction γ J'}
def Optimal (V W : Set (Fin n → ℝ)) : Prop :=
  Subvariety L J₀ Γ W ∧ W ⊆ V ∧
    ∀ W', Subvariety L J₀ Γ W' → W ⊂ W' → W' ⊆ V → defect L J₀ Γ W < defect L J₀ Γ W'
def ZilberPink : Prop :=
  ∀ (n : ℕ) (L : LieLattice n) (J₀ : Fin n → ℝ) (Γ : Subgroup (GL (Fin n) ℤ)),
    J₀ ∈ periodPoints L → Arithmetic L J₀ Γ →
      WellDefined L J₀ Γ ∧ (∀ V, Subvariety L J₀ Γ V → {W | Optimal L J₀ Γ V W}.Finite) ∧ AtypFinite L J₀ Γ
def EffectiveBound : Prop :=
  ∀ (n : ℕ) (L : LieLattice n) (J₀ : Fin n → ℝ) (Γ : Subgroup (GL (Fin n) ℤ)) (s : ℕ),
    J₀ ∈ periodPoints L → Small L s → Index L J₀ Γ s → OptimalBound L J₀ Γ fun δ => ack 22 (δ + s + 1)
\end{Verbatim}

\subsection*{Excerpt from \texttt{ZilberPinkHeights.lean}}
\begin{Verbatim}[fontsize=\scriptsize,baselinestretch=0.88,breaklines=true]
def ackermannBound (s : ℕ) : ℕ := ack 20 (s + 9)
def towerBound (n κ δ e : ℕ) : ℕ := iteratedTower (n ^ 2 + 99) (δ + e + κ)
def ForAllData (P : ∀ {n : ℕ} (_ : LieLattice n) (_ : Fin n → ℝ) (_ _ : ℕ), Prop) : Prop :=
  ∀ (n : ℕ) (L : LieLattice n) (J₀ : Fin n → ℝ) (M s : ℕ),
    J₀ ∈ periodPoints L → Small L s → 0 < M → 3 ∣ M → M ≤ s → P L J₀ M s
structure ProjectiveModel (R : ℕ) (ζ : ℂ) : Prop where
  card : r ≤ R
  form : ∃ k, 0 < k ∧ k ≤ R ∧ (∀ i, IsForm L J₀ Γ k (θ i)) ∧
    ∀ j f, IsForm L J₀ Γ (k * j) f → ∀ x ∈ cone L J₀ θ (hermitianDomain L J₀),
      ∃ (e : ℕ) (P Q : MvPolynomial (Fin r) ℂ), P.IsHomogeneous (e + j) ∧ Q.IsHomogeneous e ∧
        eval x Q ≠ 0 ∧ ∀ J B, IsFrame L J₀ J B → f B * eval (θ · B) Q = eval (θ · B) P
  ne : 0 ∉ cone L J₀ θ (hermitianDomain L J₀)
  sep : ∀ J ∈ hermitianDomain L J₀, ∀ J' ∈ hermitianDomain L J₀,
    cone L J₀ θ {J} = cone L J₀ θ {J'} → ∃ γ ∈ Γ, J' = arithmeticAction γ J
  alg : ∃ P : MvPolynomial Unit ℤ, P ≠ 0 ∧ SizeAtMost R P ∧ aeval (fun _ => ζ) P = 0
  eqn : ∃ 𝓔 𝓧 : Set (MvPolynomial (Option (Fin r)) ℤ), (∀ P ∈ 𝓔 ∪ 𝓧, SizeAtMost R P) ∧
    cone L J₀ θ (hermitianDomain L J₀) =
      {x | (∀ P ∈ 𝓔, aeval (fun o => o.elim ζ x) P = 0) ∧ ∃ P ∈ 𝓧, aeval (fun o => o.elim ζ x) P ≠ 0}
def ModelBound (ζ : ℂ) (C : ℕ → ℕ → ℕ) (κ : ℕ) : Prop :=
  ∀ V, Closed L J₀ Γ V →
    (∃ (δ D : ℕ) (K : IntermediateField ℚ ℂ), FinitelyGeneratedOfDegree D K ∧ ζ ∈ K ∧ CutOutOverField L J₀ θ K δ V) ∧
    ∀ (δ D e : ℕ) (K : IntermediateField ℚ ℂ), 0 < e → FinitelyGeneratedOfDegree D K → ζ ∈ K →
      CutOutOverField L J₀ θ K δ V →
        FewOptimal L J₀ Γ θ K (C δ e * (D : ℝ) ^ (1 / (e : ℝ))) ((C δ 1 * D : ℝ) ^ κ) V
def OptimalHeights (c : ℕ → ℕ) : Prop :=
  ∀ V, Closed L J₀ Γ V → ∀ b, CutOutOverIntegers L J₀ θ b V →
    {W | Optimal L J₀ Γ V W}.Finite ∧ {W | Optimal L J₀ Γ V W}.ncard ≤ c b ∧
    ∀ W, Optimal L J₀ Γ V W → CutOutOverIntegers L J₀ θ (c b) W ∧
      (krullDimension L J₀ Γ W = 0 → ∀ x ∈ cone L J₀ θ W, ∀ i j,
        ∃ P : MvPolynomial Unit ℤ, P ≠ 0 ∧ SizeAtMost (c b) P ∧ aeval (fun _ => x i / x j) P = 0)
def AnyModelBounds : Prop :=
  ForAllData fun {n} L J₀ M s => ∀ Γ, Index L J₀ Γ s → ∀ (r : ℕ) (θ : Fin r → FrameMatrix L J₀ → ℂ) ζ,
    ProjectiveModel L J₀ θ (Γ ⊓ congruenceSubgroup L J₀ M) s ζ →
      ∃ ξ, ProjectiveModel L J₀ θ (Γ ⊓ congruenceSubgroup L J₀ M) (ackermannBound s) ξ ∧
        ModelBound L J₀ θ Γ ξ (towerBound n (ackermannBound (ackermannBound s))) (ackermannBound (ackermannBound s)) ∧
        OptimalHeights L J₀ θ Γ fun b => ackermannBound^[12] (b + s)
\end{Verbatim}

\end{document}